\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm]{geometry}
\usepackage{xcolor}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=black,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The orders of the free Burnside groups of exponent four},
pdfauthor={Xulei Sun, Ruiyang Hu and Siyan Li}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbf F_2}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Cyc}{\mathcal C}
\newcommand{\olL}{\overline L}
\newcommand{\wh}{\widehat}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{The orders of the free Burnside groups\\of exponent four}
\author{Xulei Sun\thanks{Yale University, \texttt{xulei.sun@yale.edu}.}
\and Ruiyang Hu\thanks{Shanghai Jiao Tong University, \texttt{huruiyang@sjtu.edu.cn}.}
\and Siyan Li\thanks{University of Science and Technology of China.}}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
We determine the order of the free Burnside group \(B(r,4)\) for every
rank \(r\), together with the order of each of its lower central
factors. The binary logarithm of \(|B(r,4)|\) is
\(((4+2\sqrt2)^r-(4-2\sqrt2)^r)/(4\sqrt2)+(r-1)2^r+1
-\binom r2-\binom r3-\binom r4\). Before this the order was known
only for \(r\le6\), and in general only up to exponential bounds. The
proof works one support at a time. On a support of size \(s\ge5\) the
contribution is \(P_{2s}/2+2s-1\), where \(P_j\) is the \(j\)th Pell
number. We use the multilinear commutator spaces and tests of Zhou
and Gao, relate commutators with repeated generators to multilinear
ones by identifying inputs, and use affine groups over the field of
two elements to show that the remaining commutators are nonzero.
Some steps rely on finite calculations over this field. A separate
computation in rank seven, which does not use the general count,
confirms \(|B(7,4)|=2^{123046}\). The proofs of the order and
factor formulas in all ranks and of the class \(3r-2\) for \(r\ge7\)
have been formalized in Lean~4. In addition to the usual axioms of
Lean, the verification relies on the compiler for finite calculations.
\end{abstract}

\section{Introduction}

Let \(B_r=B(r,4)\) be the free group of rank \(r\) modulo the subgroup
generated by all fourth powers. Sanov's theorem gives finiteness for
every finite \(r\). We refer to Vaughan-Lee and Zel'manov
\cite[pp.~261--262, 267--268]{VZ} for the history of this problem.
The bounds of Mann \cite{Mann}, as stated in \cite[p.~267, (3)]{VZ},
give
\[
 \tfrac12\,4^r\le \log_2|B_r|<\tfrac12(4+2\sqrt2)^r .
\]
The nilpotency class is \(3r-2\) for \(r\ge3\), by the results of
Gupta and Newman and of Razmyslov recorded in \cite[p.~268]{VZ}.
The class bound also follows from the factor formula below.

\begin{theorem}\label{thm:order}
For \(r\ge1\), the order of \(B_r\) is \(2^{N_r}\), where
\[
 N_r=\frac{(4+2\sqrt2)^r-(4-2\sqrt2)^r}{4\sqrt2}
       +(r-1)2^r+1-\binom r2-\binom r3-\binom r4 .
\]
In particular \(N_r=(4+2\sqrt2)^r/(4\sqrt2)+O(r2^r)\).
\end{theorem}

The first values are
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrr@{}}
\toprule
\(r\)&1&2&3&4&5&6&7&8&9\\
\(N_r\)&2&12&69&422&2728&18\,191&123\,046&837\,223&5\,709\,579\\
\bottomrule
\end{tabular*}
\end{center}
The first group is cyclic. For ranks two to four see Havas and
Newman \cite[\S3.1]{HN}, who report the computations of Bayes,
Kautsky and Wamsley in rank three and of Alford, Havas and Newman
in rank four. Newman and O'Brien \cite[pp.~593--594 and \S7]{NO}
give the order in rank five. The rank-six calculation is in
\cite[Theorem~1]{SH}.

Write \(\gamma_1=G,\ \gamma_{n+1}=[\gamma_n,G]\) and
\(\gr_n G=\gamma_n/\gamma_{n+1}\). The support of a commutator is the
set of generators occurring in it. In \(\gr_n B_s\) write \(f_{s,n}\)
for the binary logarithm of the order of the subgroup spanned by
commutators with full support. Write \(e_s=\sum_n f_{s,n}\).
The first factor of \(B_r\) is \(C_4^r\). All later factors are
elementary abelian.

Let \(P_0=0,\ P_1=1,\ P_{j+2}=2P_{j+1}+P_j\). Use square brackets
for truth values and set \(\binom md=0\) for \(d<0\) or \(d>m\).
Put
\[
 b_0=b_1=0,\quad b_2=1,\quad b_m=\lceil P_m/2\rceil-1\quad(m\ge3),
 \qquad \delta_m=[m\ge6,\ m\not\equiv1\pmod4].
\]

\begin{theorem}\label{thm:layers}
For every \(n\ge1\),
\[
 \log_2|\gr_n B_r|=\sum_{s=1}^r\binom rs f_{s,n}.
\]
For \(1\le s\le3\) the rows \((f_{s,n})_{n\ge s}\), with trailing
zeros suppressed, are
\((2)\), \((1,2,3,2)\) and \((2,8,15,8,6)\), respectively.
For \(s\ge4\),
\begin{equation}\label{eq:layers}
\begin{split}
 f_{s,n}={}&(s-1)[n=s+1]+s[n=s+2]\\
 &+\sum_{\substack{k+m=s,\ 0\le d\le m\\3k+m+d=n}}
 \binom sk\left(\binom md b_m+H(m,d,k)\right).
\end{split}
\end{equation}
Here \(k,m\ge0\). Take the first applicable line in
\[
 H(m,d,k)=
 \begin{cases}
 \delta_m & k+d=0,\\
 0 & m=0\text{ or }2,\\
 \binom md & m\ge4\text{ even},\\
 m & k=0,\ d=1,\ m\equiv1\pmod4,\\
 \binom{m-1}d & \text{otherwise}.
 \end{cases}
\]
In particular \(e_s=P_{2s}/2+2s-1-[2\le s\le4]\) for \(s\ge1\).
\end{theorem}

In a commutator contributing to the sum, \(k\) generators occur three
times. Of the other \(m\), exactly \(d\) occur twice. The spans for
different multiplicities on the same support can intersect.
For example, when seven letters occur in weight eight, one dependence
involves all seven choices of the doubled letter. This accounts for
the difference between \(7\) and \(\binom61\) in the last line.

Our use of Zhou and Gao \cite{ZG} concerns their multilinear spaces
in the variety of all groups of exponent dividing four. Their later
arguments on repeated inputs use extra laws in a subvariety. We give
the arguments for repeated inputs in the full variety. In particular,
the lifting of a relation through two successive factors depends on
the dimension \(s-1\) in the first term of \eqref{eq:layers}.
The two displayed terms outside the sum come from one Lie ideal.

The proof is organized by support. Deleting generators gives commuting
idempotents on each lower central factor, which yields the sum over
supports in Theorem~\ref{thm:layers} (Section~\ref{sec:filtration}).
On a fixed support every commutator in the sum uses each generator
once, twice or three times. Section~\ref{sec:multi} recalls the
multilinear spaces of Zhou and Gao and the tests by which they detect
nonzero commutators, and proves the parts of their dimension formula
that we need. Section~\ref{sec:engel} studies the Lie ideal
responsible for the two terms outside the sum. Affine groups over
\(\F\) show that both of its nonzero layers survive.
Section~\ref{sec:fold} relates commutators with repeated generators
to multilinear ones by identifying inputs, and computes the ranks
detected in this way. Section~\ref{sec:mark} detects the remaining
directions by tests with one additional mark.
Section~\ref{sec:faces} proves the relations among these directions
that give the matching upper bound, including their lifting to the
free group. Section~\ref{sec:count} combines these results and proves
Theorem~\ref{thm:layers}. Section~\ref{sec:seven} checks the order of
\(B(7,4)\) by a separate computation, which uses a few local results
from the earlier sections but not the general count of
Section~\ref{sec:count}.

Theorems~\ref{thm:order} and~\ref{thm:layers} and the assertion on
the class for \(r\ge7\) have complete proofs in Lean~4. These include
the multilinear results needed from \cite{ZG} and the rank-six
calculation of \cite{SH}. The proofs use propositional
extensionality, choice and quotient soundness, and rely on Lean's
compiler and its execution of certain finite tests.
Section~\ref{sec:formal} describes the formalization and a different
proof of Proposition~\ref{prop:star} used there.
Appendices~\ref{sec:replay} and~\ref{sec:lean-replay} give the
commands for the calculations and the formal proofs.

\section{Filtrations and substitution}\label{sec:filtration}

Use \([a,b]=a^{-1}b^{-1}ab,\ a^b=b^{-1}ab\) and left-normed
commutators. Products of operators act from left to right. We include
the elementary filtration arguments to specify the precision of
substitutions used below.

For completeness, if \(H\) is finite and \(t^2\in H\) in a group of
exponent dividing four, then \(\langle H,t\rangle\) is finite.
Write each element as an alternating product of coefficients in \(H\)
and copies of \(t\), with as few copies as possible. If the inner
coefficients are \(s_1,\ldots,s_l\), put \(f_i(h)=s_i h^{-1}\).
For \(l\ge |H|\) two of the successive prefix compositions, including
the empty one, agree at \(1\). Cancelling the common prefix of
bijections gives \(f_i\cdots f_j(1)=1\), with \(f_j\) applied first.
In reverse order from \(j\) down to \(i+1\), use
\(tst=s^{-1}t(t^2s^{-1}t^2)ts^{-1}\), a consequence of \((ts)^4=1\).
The coefficient at \(i\) becomes \(1\), so two copies of \(t\) can
be removed. This contradiction bounds the length. Adjoining each
generator's square and then the generator proves finiteness. The
groups in question are finite \(2\)-groups and hence nilpotent.

\begin{lemma}\label{lem:filtration}
In a group of exponent dividing four one has
\(\gamma_j^2\le\gamma_{j+2}\) for \(j\ge2\).
For the lower exponent-two central series
\(D_1=G,\ D_{j+1}=D_j^2[D_j,G]\), one has \(D_2=G^2\) and
\(D_j=\gamma_j\) for \(j\ge3\).
In \(L=\bigoplus D_j/D_{j+1}\), write \(A\) for the right adjoint
of \(a\in L_1\) and \(\wh a\in L_2\) for its square class. Then
\[
              A^2=\ad_R\wh a,\qquad [a,\wh a]=0 .
\]
\end{lemma}
\begin{proof}
Modulo \(\gamma_3\), the fourth power of a product gives
\([v,u]^6=1\). Thus \(\gamma_2/\gamma_3\) and, by bracketing, all
subsequent factors have exponent at most two.
Since \([u,x^2]=[u,x]^2[u,x,x]\),
\([\gamma_j,G^2]\le\gamma_{j+2}\). Modulo \(\gamma_4\) the group
\([G^2,G]\) is central of exponent at most two, so \([G^2,G^2]=1\).
The factors of \((uv)^2=u^2v^2[v,u]^v\) commute there. Squaring gives
the assertion for \(j=2\). For \(j\ge3,\ u\in\gamma_{j-1}\), induction
gives \(u^2\in\gamma_{j+1}\) and
\([u^2,x]\equiv[u,x]^2\bmod\gamma_{j+2}\), since \(2j-1\ge j+2\).
This suffices by generation and commutativity modulo \(\gamma_{j+2}\).

The quotient by \(G^2\) is abelian and \(G^2/\gamma_3\) is central
of exponent at most two. This gives the assertions on \(D_j\).
The inclusions \([D_i,D_j]\le D_{i+j}\) give the graded Lie algebra
over \(\F\). The two identities follow from the square formula above.
Changing the lift of \(a\) does not change its square modulo \(D_3\).
\end{proof}

In a free group in our variety, deletion of letter \(i\) induces an
idempotent \(e_i^0\) on each factor. The idempotents commute.
Multiplying \(1-e_i^0\) for letters in a specified support and
\(e_i^0\) for all other letters projects onto that support.
The projections sum to the identity and are pairwise orthogonal.
Inclusion followed by retraction identifies the component with
the full-support component on that set. This proves the support
decomposition in Theorem~\ref{thm:layers}. In the series \(D_j\)
one dimension per singleton moves from the first to the second
factor. Here \(G/G'\cong C_4^r\), and \(G'/\gamma_3\) embeds in
\(D_2/D_3\).

\begin{lemma}\label{lem:sub}
A word in \(\gamma_j B_s\) killed by all deletions is, modulo any
\(\gamma_N\) with \(N>j\), a product of commutators and their inverses
of weights at least \(j\), each using all \(s\) letters.
Consequently a multilinear zero relation of weight \(s\) on \(s\)
letters holds on arbitrary homogeneous substitutions in \(L\).
\end{lemma}
\begin{proof}
Project an expression in \(\gr_j\) onto full support. Remove the
retained commutators in the group. The remainder still satisfies
all deletion conditions, so induction applies. For the second
assertion, lift the relation to a product in \(\gamma_{s+1}\).
In every term of its deeper expression some letter occurs twice.
Assigning positive weights to the substituted inputs raises the
weight of this expression strictly above the sum of the weights.
Take \(N\) larger than that sum.
\end{proof}

Replacing a lift of a generator \(x\) by \(xv\), \(v\in D_h,\ h\ge2\),
changes a commutator of weight \(j\) by an element of \(D_{j+h-1}\).
In that factor the difference is the sum of single replacements of
\(x\) by the class of \(v\). This follows by induction on brackets
from \([ab,c]=[a,c]^b[b,c]\) and \([a,bc]=[a,c][a,b]^c\).
Conjugation errors and double replacements have higher weight.
The rule also applies to products in a fixed weight and to initially
weighted inputs with \(x\) of weight one. In particular replacing
\(x\) by \(x^{-1}=x x^2\) and taking the difference defines a map
\(\partial_x\) from weight \(j\) to weight \(j+1\). It acts as a
derivation on brackets and vanishes on generator squares.

\section{Multilinear commutators}\label{sec:multi}

For \(n\ge2\) let \(T_n\) be the full-support part of \(\gr_n B_n\).
A mark is an involution with abelian normal closure. Write \(M(n)\)
for the free object on \(n\) specified marks, obtained by imposing
these conditions on the free generators of \(B_n\). A bracket using
a mark twice vanishes, since at the first vertex joining the two
occurrences the inputs belong to the same abelian normal subgroup.
Thus \(M(n)\) has class at most \(n\).

\subsection{Lists and tests}

Fix an initial letter \(l\). A list \(w_1\cdots w_{n-1}\) of the
remaining letters stands for \([l,w_1,\ldots,w_{n-1}]\).
We call the letters of the list actors. Jacobi gives this spanning
set by expanding the subtree opposite the one containing \(l\).
For a list \(w\) put
\[
 \Cyc(w)=\sum_{\pi:\{1,\ldots,|w|\}\twoheadrightarrow\{1,2,3\}}
         w_{\pi^{-1}(1)}w_{\pi^{-1}(2)}w_{\pi^{-1}(3)},
\]
where sublists retain their original order. We call this the cubic sum.

\begin{proposition}[Zhou and Gao]\label{prop:list}
The map to \(M(n)\) is injective on \(T_n\).
The relations among lists in \(T_n\) are spanned by the
\(u\Cyc(w)t\) for which \(uwt\) lists all actors once.
\end{proposition}
These are \cite[Theorem~3.3 and Proposition~4.1]{ZG}.
For the latter presentation the normal closure of \(l\) is an
elementary abelian module. A right action is conjugation minus one.
Every unit word \(g\) acts with \((g-1)^3=0\), by taking fourth
powers of products with module elements. In the squarefree
associative algebra on the actors this gives exactly the sums
above by extracting full support. In particular, writing
\(\Sigma(A,B,C)\) for the sum of the six products in all orders,
\(\Sigma(A,B,C)=0\) on any initial input. By Lemma~\ref{lem:sub}
the inputs and the three adjoints may have arbitrary positive degrees.

Regard a bracket as a trivalent tree with \(n+1\) terminals,
including its output. On the space \(V\) with orthonormal basis
\(e_1,e_2,e_3\) over \(\F\), use the alternating bracket
\([e_i,e_j]=e_k\) for distinct \(i,j,k\).
The vertex tensor \(\eps_{ijk}=([e_i,e_j],e_k)\) is symmetric.
One may attach a rooted binary tree at any terminal, including
the output. Give three distinct external leaves the three prescribed
colors \(1,2,3\), match the other leaves in pairs, and sum the
contractions over the common color of each pair. Such a functional
is called a decorated test. Put \(Q_n\) equal to the common kernel
and \(W_n=T_n/Q_n\).

\begin{proposition}[Zhou and Gao]\label{prop:colors}
The tests descend to \(T_n\). Splitting a terminal, that is, attaching
one trivalent vertex with two new terminals, induces an injection
\(W_n\to W_{n+1}\) and sends \(Q_n\) to zero in \(T_{n+1}\).
Permutations of the terminals act on \(T_n\) and preserve \(Q_n\).
\end{proposition}
Here we use \cite[Theorem~2.7, Lemma~4.7 and Theorem~6.2]{ZG}.
The hypothesis in their Lemma~4.7 holds in the full variety by
their Theorem~2.7. On lists, interchanging the initial letter and
the output reverses the list and preserves the cubic relations.

The following description of the tests extends the two- and
four-terminal calculation of \cite[Lemma~4.9]{ZG}.
Put \(v=e_1+e_2+e_3\), \(C=v^\perp\), \(p=v+e_2,\ t=v+e_3\).
Then \(V=\langle v\rangle\perp C\). The form \(\omega\) on \(C\)
is alternating, \(\omega(p,t)=1\), and
\[
          [v,a]=a,\qquad [a,b]=\omega(a,b)v\quad(a,b\in C).
\]
Write \(M_a\) for right bracketing by \(a\) on \(V\).

\begin{lemma}\label{lem:paths}
Choose a positive even number of terminals and match them in pairs.
Assign \(p,t\) to one pair, contract every other pair by
\(p\otimes t+t\otimes p\), and give unchosen terminals the value \(v\).
These tests span the decorated tests and are linear combinations of
them. In the tree the plane edges form disjoint paths covering all
vertices. A configuration contributes one just when its pairing of
the chosen terminals and the prescribed matching form a single
alternating circuit.
\end{lemma}
\begin{proof}
Project each chosen input onto \(C\) by bracketing with \(v\).
Before projection use \([e_1,[e_2,v]]=e_2\) and \(e_3\) at the
distinguished pair. Use ordinary color pairings at the others.
A second projection at one terminal, if needed, makes the number
of leaves still to be assigned \(v\) even. Identify the colors
with the three nonzero vectors in \(\F^2\). At each nonzero vertex
the sum of its colors is zero. The outstanding colors therefore
sum to zero, so each color occurs an even number of times among
them. Summing over all pairings of these leaves counts each such
assignment an odd number of times. This realizes the test.

Resolve each edge using the orthogonal decomposition of \(V\).
At each vertex exactly two edges are in \(C\), and the vertex then
gives their inner product. A path transmits the form. A closed
component with no prescribed vectors gives \(\dim C=0\) in \(\F\).
This proves the circuit rule. Conversely expand all the decorations
and prescribed colors by the same decomposition. A nonzero term
has two external plane ends among the three prescribed colors,
since zero such ends would leave a closed component. The path
between them passes through the original tree, for the same reason.
Cutting off the decorations gives the stated matching, with the
two ends running to the prescribed colors as its distinguished
pair. Their scalar product is one.
\end{proof}

Let \(E_{ab}\) denote the test on just two terminals \(a,b\).
For \(n=2\) the tree consists of a single vertex and the test on any
two terminals gives \(([p,t],v)=(v,v)=1\). For \(n\ge3\) the test on
a comb asks whether the two terminals lie at opposite ends, each
end having two terminal neighbors. For four terminals write
\(M_{ab|ij}\) for the test with the indicated matching.
The three such tests on a given four-set sum to zero. For a fixed
comb and four selected actors, the two paths can occur only when
the first and last actors are selected and the other two straddle
one cut in the spine.

\subsection{A pair of actors}

Fix actors \(X,Y\), write \(\tau=(X\,Y)\), \(\Delta=1+\tau\),
and put \(S=\Delta T_n\). Define two subspaces of \(T_n\) by
\[
 \begin{aligned}
 J&=S+\langle\text{lists with adjacent }X,Y\rangle,\\
 K&=J+\langle\text{lists with one actor between }X,Y\rangle .
 \end{aligned}
\]
Let \(F_{XY}\) be the image of the split replacing one terminal by
\(X,Y\). In lists this inserts \(XY+YX\). The map \(j\) inserts
\(XY\) in place of a single actor. In \(T_n^+\) impose just the
relations with nonempty context and the differences of full cubic
sums. Write \(c_n\) for the common full sum. Superscripts \(+\)
on the spaces above refer to this presentation, with
\(Q_n^+=\ker(T_n^+\to W_n)\).

\begin{proposition}[Multilinear data]\label{prop:data}
For \(n\ge5\) the following assertions hold.
The end test identifies \(T_n/K\) with \(\F\). Replacing any actor
\(Z\) by \(XZY\) identifies \(W_{n-2}\) with \(K/J\), and
\(Q_n\subseteq J\). These two quotients are unchanged in \(T_n^+\).
In the enlarged space
\begin{equation}\label{eq:split}
 F_{XY}\cong W_{n-1},\quad F_{XY}\cap Q_n^+=0,\qquad
 \Delta f\equiv E_{XY}(f)\Delta(XwY)\pmod {F_{XY}}
\end{equation}
for any order \(w\) of the remaining actors. Also
\begin{equation}\label{eq:join}
 j:T_{n-1}^+\twoheadrightarrow J^+/S^+,\quad j(c_{n-1})=c_n
 \pmod {S^+},\qquad \Delta j(f)=\text{split of }f\bmod c_{n-1}.
\end{equation}
Modulo \(S^+\), the space \(Q_n^+\) is covered by \(j(Q_{n-1}^+)\).
For odd \(n\) one has \(Q_n^+\cap S^+=0\).
For \(n\ge6\) the dimensions are
\[
\begin{array}{c|rrrr}
 n\bmod4&0&1&2&3\\ \hline
 \dim Q_n^+ &2&1&2&1\\
 \dim\langle c_n\rangle &1&1&1&0\\
 \dim Q_n &1&0&1&1
\end{array}
\]
and for every \(n\ge2\),
\(\dim W_n=b_n,\ \dim T_n=b_n+\delta_n\).
\end{proposition}
The quotient and insertion statements are \cite[Lemma~4.2,
Theorem~6.1 and Lemmas~10.1--10.3]{ZG}. The end test kills \(K\)
and is nonzero. The last identity in \eqref{eq:join} follows by
expanding the split. Since \(c_n\in J^+\), the two upper quotients
are unchanged. The dimensions are \cite[Theorem~11.1 and
Corollary~11.2]{ZG}, with \(b_2=1\) by direct evaluation.
For \(n=5\) one also has \(Q_5^+=\langle c_5\rangle\) of dimension
one. We use only the multilinear assertions of these results.

For an order on the actors of a list of length \(h=n-1\ge3\), set
\[
 B(w)=[w_1>w_h],\qquad
 L_0(w)=\sum_{j=2}^{h-2}
       [\max(w_1,w_j)>\max(w_{j+1},w_h)] .
\]
Both are defined on \(T_n^+\). By \cite[Lemma~9.1]{ZG},
\begin{equation}\label{eq:scalar}
\begin{array}{c|rrrr}
 h\bmod4&0&1&2&3\\ \hline
 B(c_n)&0&1&0&1\\
 L_0(c_n)&1&1&0&0
\end{array}
\end{equation}
If \(X,Y\) are the two smallest actors then
\(B\Delta=E_{XY}\) and \(L_0\Delta=0\), directly from the comparisons.

\begin{lemma}\label{lem:insert}
For \(n\ge6\), replacing \(Z\) by
\[
                    U_Z=XZY+XYZ+ZXY
\]
in a shorter list gives the same class modulo \(S\) at every
insertion position. Its image under \(\Delta\) is zero.
For \(n\) even, \(n\ge6\), there exists \(f\in T_n\) with
\(E_{XY}(f)=1,\ \Delta f\in Q_n\).
\end{lemma}
\begin{proof}
The four-actor identity
\(\Sigma(WX,Y,Z)+\Sigma(W,X,YZ)=0\) from
\cite[proofs of Lemmas~4.2 and 10.8]{ZG} gives
\(U_ZW=ZU_W\bmod S\) on expansion. The six-term relation gives
\(\Delta U_Z=0\). For even \(n\), \(Q_n^+\) has dimension two
and its image modulo \(S^+\) has dimension at most one by
\eqref{eq:join}. A nonzero element of \(Q_n^+\cap S^+\) is
\(\Delta f\) with \(E_{XY}(f)=1\) by \eqref{eq:split}.
Pass to the ordinary quotient.
\end{proof}

\section{The ideal of third Engel commutators}\label{sec:engel}

\subsection{Short relations}

Write \(T_a(C)=A^2C+ACA+CA^2\) and \(t_a(b,c)=bT_a(C)\).
The letters in the following relations denote degree-one inputs
unless a group word is specified. A capital letter denotes the
corresponding right adjoint.

\begin{lemma}\label{lem:short}
In the group and in the Lie algebra, respectively, we have
\begin{equation}\label{eq:short}
 [a,b,c,x,x,x]\in\gamma_8,\qquad \wh y X^3 Z=0.
\end{equation}
In addition, the elements \(t_a(b,c)\) satisfy
\begin{equation}\label{eq:t}
\begin{aligned}
 t_a(b,c)&=t_a(c,b),& t_a(b,b)&=0,\\
 t_a(b,c)+t_b(a,c)+t_c(a,b)&=0,\\
 t_a(b,c)D&=t_d(b,c)A,&t_a(b,c)B&=t_b(c,b)A,\\
 t_a(b,c)AD&=t_a(a,c)CB=t_a(a,c)AB=0,\\
 t_a(a,c)BD&=t_a(a,b)CD .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Here and in the small-rank calculation we use upper collection
as in \cite[\S3]{SH}. We give the verification details.
Through weight \(c-1\) keep ordered names with definitions and
expressions for their squares and commutators. For each expression
of nominal weight at most \(c\) add a central binary variable for
its discrepancy modulo \(D_{c+1}\), keeping definitions exact.
The nominal weight of a square is one more than that of the name.
The two collections at an overlap of three names have the same
old part, which is checked before recording the difference of
the tails. For each nonempty increasing word of total weight at
most \(c\), collect its fourth power, check that the old part is
empty, and record the tail. Eliminate the binary rows, retaining
new commutators and, in weight two, squares in preference to other
columns. Check that every free column defines a new name with
empty old part. Substitution gives the next table. Each row follows
from a group equality, so zero coordinates certify an equality
without a consistency assumption on the table.

For the first assertion take generators \(a,b,c,x=1,0,2,3\)
numbered from zero and collect through weight seven.
The last extension has \(4157\) columns and rank \(4077\).
The complete successive commutators are the single names
\(8,16,44,122\) and the empty word. For the second assertion use
\(y,x,z=0,1,2\) through weight six. The last extension has \(355\)
columns and rank \(347\). Starting with the square of \(y\), the
successive leading coordinates are \(3,9,18,34\) and zero.
For \eqref{eq:t} take \(a,b,c,d=0,1,2,3\) through weight six
(\(1731\) columns, rank \(1647\) at weight six). Apply the bracket
tables to the three lists defining each \(t\), then to the displayed
tails. Adding the two sides gives the zero vector in each case.
These four-generator checks allow arbitrary substitutions by
relative freeness.
\end{proof}

\begin{lemma}\label{lem:ideal}
Let \(R\) be the Lie ideal generated by \(uX^3\) for \(x\in L_1\)
and \(u\in L_1\cup L_2\). Then \([R,L_{\ge2}]=0\).
The generators starting in \(L_2\) are central. For \(u\in L_{\ge3}\)
and \(h\in L_{\ge2}\) we have
\[
             uX^3=0,\qquad uT_x(H)=0.
\]
In \(\olL=L/R\) the cube of every degree-one adjoint is zero.
\end{lemma}
\begin{proof}
Take a comb of length \(p\ge3\). Group its initial segment and
last two inputs as \(a,b,c\). By Lemma~\ref{lem:sub} the first
word of \eqref{eq:short} then has weight at least \(p+5\).
Its leading term vanishes. Replacing \(x\) by \(xv'\) with \(v'\)
of weight \(j\ge2\) representing \(h\) and taking the difference
in weight \(p+j+2\) gives the second vanishing.

For \(U=\ad_R u\), Jacobi gives
\[
 \ad_R(uX^3)=UX^3+XUX^2+X^2UX+X^3U=UX^3+X^3U,
\]
since the middle terms sum to \(\Sigma(U,X,X^2)\).
The space \(L_2\) is spanned by square classes, by polarizing
the square of a product. Thus \(v'X^3\), \(v'\in L_2\), centralizes
\(L_1\) by \eqref{eq:short}, and centralizes \(L_2\) by the square
identity. It is central. Acting on \(L_{\ge2}\) with the displayed
adjoint now gives zero. The centralizer of \(L_{\ge2}\) is an ideal.
\end{proof}

\begin{proposition}\label{prop:Redges}
On a support of size \(s\ge5\), \(R\) is zero outside weights
\(s+1,s+2\). Its dimensions there are at most \(s-1,s\), respectively.
\end{proposition}
\begin{proof}
On \(R\) the degree-one adjoints commute and have square zero.
The six-term identity removes the terms with three different
letters from the expansion of a cube. Thus central generators
starting in \(L_2\) use at most four names. The degree-four
generators are spanned by the \(t_a(b,c)\) on basis letters,
since \(bA^3=t_a(b,a)\). Conversely
\(t_a(b,c)=a(T_b(C)+T_c(B))\) by \eqref{eq:t}. The operator sum
is the mixed part of \((B+C)^3\), so \(t_a(b,c)\in R\).

For distinct \(a,b,c\) append the remaining letters once each.
The first subscript may be exchanged with any tail letter by
\eqref{eq:t}. Write \(r_{bc}\) for the result. These are indexed
by unordered pairs and satisfy the triangle relation, so the
pairs through a fixed vertex suffice. If \(a\) is repeated in
the tail, the result vanishes. A repetition of \(b\) or \(c\)
reduces to \(t_i(i,j)=jI^3\), \(I=\ad_R i\), with a tail.
In this case a further occurrence of either \(i\) or \(j\) gives
zero. The last line of \eqref{eq:t} leaves only the index \(i\).
There is always an extra tail letter for these identities since
\(s\ge5\). Denote the resulting class by \(r_i\).
\end{proof}

\subsection{A functional on permutations}

A single formula supplies witnesses for both upper bounds.
For a list \(w\) of \(h\) distinct, totally ordered letters put
\begin{align}
 J_0(w)&=\sum_{\substack{1\le i,\ i+2\le j\\j+1\le h}}
 [\max(w_{i+1},w_j)>\max(w_i,w_{j+1})],\notag\\
 I(w)&=\sum_{j-i\ge2}[w_i>w_j]+J_0(w)\quad\text{in }\F .
 \label{eq:functional}
\end{align}
The second summand counts pairs of disjoint adjacent pairs whose
largest letter occupies one of the two inner positions.

\begin{lemma}\label{lem:scalar}
For arbitrary contexts \(u,t\) and \(|w|=m\ge3\), with all letters
of \(uwt\) distinct, one has
\[
                       I(u\Cyc(w)t)=m\bmod2 .
\]
\end{lemma}
\begin{proof}
Exchange two consecutive letters \(a,b\) in the total order.
The change in the first sum is the indicator that they are
nonadjacent in the list. With initial and output terminals
\(\alpha,\beta\), this is \(E_{\alpha\beta}+M_{\alpha\beta|ab}\).
The change in \(J_0\) is a sum over pairs \(c,d\) smaller than both.
For each such pair list the four letters in their order of occurrence
as \(x_1,x_2,x_3,x_4\). Both outer pairs \(x_1,x_2\) and \(x_3,x_4\)
must be adjacent, and exactly one of \(x_2,x_3\) must belong to
\(\{a,b\}\). This is precisely the test with matching
\((\alpha,\beta),(a,b),(c,d)\). The paths have pairs
\((\alpha,x_1),(x_2,x_3),(x_4,\beta)\) when the adjacencies hold.
Lemma~\ref{lem:paths} and Proposition~\ref{prop:list} show that
the value on the contextual sum is unchanged.

Put the context letters above all letters of \(w\), and order the
latter increasingly along \(w\). Comparisons involving a context
letter are constant under the allocations and occur an even number
of times. Write \(C_m=\Cyc(1\cdots m)\).
The parity of the sum of the numbers of descents on \(C_m\) is
zero. Descents occur only between columns, and the two boundaries
have equal counts by cyclically permuting the columns. Each pair
is inverted in \(3(3^{m-2}-2^{m-2})\) allocations. Hence the first
sum in \eqref{eq:functional} gives \(\binom m2\) modulo two.

In \(C_{n+1}\) the allocations putting the smallest two letters
in different columns cancel for \(J_0\) by interchanging their
columns. Otherwise merge them to get an allocation in \(C_n\).
If \(w^+\) splits the minimum of a list \(w\) into the two
minima in increasing order, and \(a\) entries preceded it, then
\[
      J_0(w^+)+J_0(w)=a+\#\{\text{descents of }w\}\pmod2 .
\]
Old pairs meeting the minimum retain the copy next to
their other letter. If the two copies belong to different pairs
they occupy the two inner positions and give zero. Paired together,
they count ascents strictly to their left and descents strictly
to their right. This gives the formula, including \(a=0\).
On \(C_n\) the sum of \(a\) is \(n-1\) modulo two by the inversion
count. Hence \(J_0(C_3)=0\) and
\(J_0(C_{n+1})+J_0(C_n)=n-1\) for \(n\ge3\).
Thus \(J_0(C_m)=\binom{m-1}2-1\) in \(\F\). Adding gives the claim.
\end{proof}

There is a finite check of the order changes independent of the
color calculation. Keep the \(k=2\) or \(4\) selected positions in
input order. In each of \(u,w,t\) record which gaps, including the
end gaps, are nonempty. Within a gap of \(w\) the tests depend only
on the set of columns occupied. If at least two columns are used,
interchanging two of those columns within the gap pairs the
allocations. Otherwise the gap can be replaced by one symbol.
This leaves \(\binom{k+2}2 2^{k+3}\) cases, namely \(192\) and
\(1920\). Enumerating surjections on the shortened middle list
of length at most nine gives zero in every case, with all three
partitions into pairs checked for \(k=4\).

\subsection{Affine groups}

\begin{theorem}\label{thm:ideal}
The two bounds of Proposition~\ref{prop:Redges} are attained.
\end{theorem}
\begin{proof}
Take the unital free associative algebra over \(\F\) on
\(X_1,\ldots,X_h\), \(h\ge3\). Set words of length \(>h+1\)
equal to zero. Factor by the two-sided ideal generated by
\((g-1)^3\) for all positive words \(g\) in the \(1+X_i\).
Call the quotient \(A_h\) and its positive ideal \(J_+\).

Define a functional on the truncated algebra by giving every
full-support word of length \(h+1\) value one, every full-support
word of length \(h\) value \(I\), and all others zero.
We check it on \(U(g-1)^3V'\) with monomial contexts.
For length \(h+1\) one may compute in
\[
 \F[x_1,\ldots,x_h]/(x_i^3,\ x_i^2x_j+x_ix_j^2).
\]
Commutation and transfer of the unique repetition preserve
the value, and any multiple of a cube in that degree misses a letter.
Two square factors multiply to zero. If \(p_i\) is the parity of
the occurrences of \(i\) in \(g\), then
\((g-1)^2=\sum_i p_i x_i^2\). On a support \(B\) of size at least
two the coefficient with one repetition in \((g-1)^3\) is
\(|B|\prod_{i\in B}p_i\), by choosing the squared letter. For a
singleton it is zero. The square already uses the only allowed
repetition. Thus the contexts together must be squarefree and
have support complementary to \(B\).

For length \(h\) choose one occurrence in \(g\) of each letter of
this complement of the contexts. In their original order the
selected occurrences give exactly a cubic sum with the given
contexts. For \(|B|\ge3\) Lemma~\ref{lem:scalar} gives total value
\(|B|\prod_{i\in B}p_i\), cancelling the previous value. For
\(|B|\le2\) both are zero. The functional therefore descends.

Let the group of units generated by \(1+X_i\) act on copies of
the additive group of \(A_h\) by right multiplication. The units
have positive word representatives since \(X_i^3=0\).
Each satisfies \(g^4=1\) and \(1+g+g^2+g^3=0\), so the semidirect
product has exponent dividing four. Filter its linear parts by
\(1+J_+^n\) and its translations by \(J_+^{n-1}\).
Bracket weights add. For generator translations \(v_i\), the leading
translation of a bracket begins with \(v_iX_j+v_jX_i\).
Appending a letter multiplies the old term by its variable and adds
its translation times the associative Lie expansion of the prefix.
This follows by multiplying affine pairs. At weight \(h+2\)
higher terms vanish, and the functional reads only the commutative
value. The contributions from translations after the first two
letters then vanish.

For \(r_{bc}\) use \(h=s-1\), send letter \(i\) to pure translation
by \(1\), and give the others independent units and zero translation.
The value is \([i=b]+[i=c]\). In particular the two contributions
when \(i=a\) cancel. These are the incidence vectors of the edges,
of rank \(s-1\). For \(r_i\) use \(h=s\), with all units present
and independent translation coordinates. The first four inputs
give, after commutation, \(v_j X_i^3+v_i X_j X_i^2\).
After the tail the value is the \(i\)th unit vector. This gives
rank \(s\).
\end{proof}

\begin{corollary}\label{cor:lambda}
For the word of \cite[\S3]{ZG}, put
\[
 \lambda=[y,x,x,x,z][y,x,x,y,z,x][y,x,x,z,x,z,z][z^2,x,y^2,x,x].
\]
For every \(s\ge3\) the word \([\lambda,z_4,\ldots,z_s]\) on distinct
generators lies in \(\gamma_{s+2}\setminus\gamma_{s+3}\) of \(B_s\).
\end{corollary}
\begin{proof}
The four factors have \(D\)-weights at least \(5,6,7,7\).
The first factor with its tail gives the second translation
calculation above with \(i=x\), valid also for \(s=3,4\).
\end{proof}

\section{Identifying inputs and polarizing}\label{sec:fold}

Throughout Sections~\ref{sec:fold}--\ref{sec:count} we take
\(s\ge7\) unless a smaller support is specified. We work in \(\olL\)
when evaluating Lie brackets, and in \(B_s\) when lifting relations.
A profile specifies the multiplicity of each letter in an ordinary
bracket. Its space is the span of all brackets of that profile.
An input of degree two of the form \(\wh x\) can be expanded into
two successive actions of \(x\), by Lemma~\ref{lem:filtration},
after choosing a different initial terminal.

For a profile \(\alpha\) of weight \(n\), substitute for each letter
a product of \(\alpha_i\) new letters, in disjoint blocks. Project
onto full support on the \(n\) new letters. This gives the complete
polarization in \(T_n\). It is the sum of the permutations within
each block, with no division by factorials. It kills every other
profile of the same weight, since some block then receives too few
occurrences. Write \(\Pi\) for the collection of these maps followed
by projection to \(W_n\). On \(R\) even the \(T_n\)-valued maps are
zero. In \(t_a(b,c)\) the repeated pair gives a six-term sum, and
\(jI^3\) gives the same sum on three letters. Thus \(\Pi\) is
defined on the quotient. The rank of \(\Pi\) is the sum of its
ranks on the profiles. Its kernel is spanned by their individual
kernels, even when the profile spaces intersect.

\subsection{Ordinary pairs}

\begin{lemma}\label{lem:four}
Every bracket with a letter occurring at least four times vanishes
in \(\olL\) on the supports under consideration.
\end{lemma}
\begin{proof}
Choose two occurrences of \(x\) as \(X,Y\), and a different initial
letter. Their interchange differences vanish. The representative
outside \(K\) can have two further copies of \(x\) immediately
after the first, giving a cube. Representatives of \(K/J\) can
use a third copy as the intervening actor, also giving a cube.
Here and below we use Proposition~\ref{prop:data} before identifying
any labels. The remaining adjacent pair becomes \(\wh x\).

Now take \(x,\wh x\) as the designated pair, with another \(x\)
left over. The split vanishes since \([x,\wh x]=0\).
In \eqref{eq:split} use the remaining \(x\) as initial letter.
Both opposite-end lists then vanish at their first bracket.
The same choice kills the representative outside \(K\).
The adjacencies give cubes, and for separated insertion we may put
the remaining \(x\) between the pair, choosing a different initial
letter. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:merge}
Identify actors \(X,Y\) in \(T_n\), \(n\ge6\), with a common
degree-one letter \(x\). Other inputs may be generator letters or
their square classes. In \(\olL\) the following statements hold.
A list sum with \(E_{XY}=0\) can be written using one square input
in place of the two letters. In that shorter space every element
of \(Q_{n-1}\) evaluates to zero with this square input.
\end{lemma}
\begin{proof}
The interchange space vanishes. The operation \(U_Z\) of
Lemma~\ref{lem:insert} becomes zero. Move it to the last
position, where the prefix has at least three inputs. For a
square input \(Z\) apply Lemma~\ref{lem:ideal}. For a letter \(Z\)
expand the prefix into ordinary combs, possible in degree at least
three. Move the insertion to the first actor of each comb. The
result starts with \(t_x(b,c)\) and belongs to \(R\).
Since \(U_Z\) induces the isomorphism onto \(K/J\), this leaves
only the adjacency \(XY\) when \(E_{XY}=0\).

It remains to kill \(j(Q_{n-1})\) after identification. For
\(n\equiv2\pmod4\) the source is zero. For \(n\equiv1\pmod4\)
the restriction of \(j\) to \(Q_{n-1}^+\) has rank one by
\cite[proof of Corollary~11.2]{ZG}. Its image is
\(j(c_{n-1})=c_n\bmod S^+\), as \(c_n\ne0\) and
\(Q_n^+\cap S^+=0\). It dies on passing to \(T_n\).

Suppose \(n\equiv0,3\pmod4\). Take a full cubic on the \(n-3\)
remaining actors and apply \(U_Z\) to each term at an interior
position. The result lies in \(J\), since its image in \(K/J\)
is zero. It is killed by \(\Delta\), so it belongs modulo \(S\)
to \(j(Q_{n-1})\) by \eqref{eq:split}--\eqref{eq:join}.
Order \(X,Y\) first. Now \(L_0\) kills both \(S^+\) and \(c_n\).
The sum of its three values under insertion of \(U_Z\) is the
old \(L_0\). The cuts crossing either boundary of the
inserted segment see a new minimum twice and the old letter once.
The internal cuts cancel in pairs, by comparing the fixed first
and last letters with \(Z\) or with a minimum. Thus the value
on our sum is one by \eqref{eq:scalar} at length \(n-3\).
This generates the at most one-dimensional \(j(Q_{n-1})\)
modulo \(S\), and its evaluation is zero by the first paragraph.
\end{proof}

With another ordinary pair available one can always make the end
test zero on the first pair. Place the first pair at opposite ends
and use \(U_Z\) on the other pair at an interior position. This
adds zero to the evaluation and one to the test. For two letters
of a triple, exchange an end occurrence with the third occurrence
at an interior position and add the interchange difference.
Thus we may merge ordinary doubles first, and then two letters
of each triple. If there are no triples, leave one specified
double until last. The list before each merge has at least
\(s+1\) inputs.

\subsection{The ranks detected by polarization}

Write \(K_0\) for the set of tripled letters, \(M\) for its complement,
and \(D\subseteq M\) for the doubles. Put \(k=|K_0|,\ m=|M|,\ d=|D|\).
In this notation \(K_0\) is a set of generators, distinct from the
list space \(K\). Every triple after merging has the form
\(x,\wh x\). We use a contraction \(p_{XY}\) which puts the same
basis color at the two specified terminals and sums over it.
We apply tests to the resulting tensor on the remaining terminals.
It need not be a tree.

\begin{lemma}\label{lem:contract}
Polarizing a square input splits it into a bracket. Polarizing
\(x,\wh x\) gives the tensor
\(\eps(U,V',W)\,p_{XY}f\) on the three new labels and the remaining
terminals, where \(f\) is the original tree tensor. In either case
the resulting tests recover every old test on the split source or
on the contraction, respectively. Vanishing of all tests is
preserved. If \(X,Y\) are inserted as \(XZY\), contraction restores
the shorter tensor.
\end{lemma}
\begin{proof}
The two orders at a square give a bracket by Jacobi.
For a triple, equal colors give zero by pairing terms. With three
distinct colors, grouping by the color in the single slot gives
\(\sum_i f(\ldots,e_i,\ldots,e_i,\ldots)\).
For the last assertion use
\(\sum_i M_{e_i}M_zM_{e_i}=M_z\), which follows on basis colors.

For a split use Proposition~\ref{prop:colors}. For a factor
\(\eps\), leave the three distinguished leaves of an old test free.
The resulting tensor is its value times \(\eps\), by color symmetry
and the zero sum of the binary colors. Contract it with the new
factor using
\(\sum_{i,j,k}\eps_{1ij}\eps_{2ik}\eps_{k3j}=1\).
The only nonzero triple is \((3,2,1)\). This is a decorated test
with two additional pairings and one additional vertex.
Conversely any new test can be expanded by Lemma~\ref{lem:paths},
including the added vertex in the external diagram. A closed
plane component gives zero. The two prescribed plane ends must
run through the old diagram, since it contains a vertex. Cutting
at the old terminals gives a sum of old tests. This argument also
applies after contracting several terminal pairs.
\end{proof}

For \(m\ge2\) every profile has polarization rank at least \(b_m\).
Start with representatives of a basis of \(W_m\), split the double
letters and insert the triples by separated insertion, using
Lemma~\ref{lem:contract}. In constructing the representatives before
polarization a split at a leaf of \([A,Z]\) is realized by replacing
it by \([A,X,Y]\) and then identifying \(X,Y\). Equivalently, one
can use a square slot. In either construction the argument concerns
formal representatives, so it requires no choice of an equivariant
section.

\begin{lemma}\label{lem:even}
Assume \(k+d>0\). When \(m\ge4\) is even, the profile has dimension
\(b_m+1\) in \(\olL\), all detected by \(\Pi\). For \(m=2\) its
dimension and rank are \(b_2=1\). For \(k=0,\ m\) odd the
polarization rank in \(W_n\) is \(b_m\), and the profile has
dimension at most \(b_m+1\). If also \(d=1,\ m\equiv1\pmod4\),
polarization into \(T_{m+1}\) detects all \(b_m+1\) dimensions.
\end{lemma}
\begin{proof}
With no triple, Lemma~\ref{lem:merge} leaves the last ordinary
pair, a shorter space of dimension at most \(b_m\), and at most
one end representative. Polarization at the last pair applies
\(\Delta\) on \(T_{m+1}\), followed by splits at the other doubles.
For \(m\) even, \(Q_{m+1}^+\cap S^+=0\), and the end symmetrization
is independent of the split space by \(B\) in \eqref{eq:split}.
The reason is that \(B\) kills the split when the pair is smallest, and has
value one on this symmetrization. Hence the rank in \(W_{m+1}\)
is \(b_m+1\). For odd \(m\), Lemma~\ref{lem:insert} accounts for
the end representative by an element invisible in \(W_{m+1}\).
If \(m\equiv1\) and \(d=1\), then \(L_0(c_{m+1})=1\) and
\(L_0(S^+)=0\), so passage from the enlarged space to \(T_{m+1}\)
does not kill any part of \(S^+\).

Suppose \(k>0\). Adjacent \(x,\wh x\) give zero. The split for
this pair vanishes, as does its interchange space if \(k\ge2\).
In fact the two end lists of \eqref{eq:split} can then have another
pair adjacent in the middle. If \(k=1\) and \(m\ge4\) is even,
the split and \(Q_{m+2}\) together contain the interchange space,
by Lemma~\ref{lem:insert} and \eqref{eq:split}.
The kernel \(Q_{m+2}\) dies by Lemma~\ref{lem:merge} since there
is a square slot.

With at least two such pairs, the representative outside \(K\)
for one pair can contain the other pair consecutively. Modulo
all the \(J\)'s we therefore reduce by separated insertion to
one fewer pair. An initial letter and an insertion position
outside all pairs may be fixed when \(m\ge2\), so this maps the
remaining adjacency and interchange relations to zero modulo
their counterparts. For the last pair Proposition~\ref{prop:data}
leaves \(b_m+1\) dimensions at most. If \(m=2\), only one
separated list remains on three actors.

For the reverse inequality with \(m\ge4\) even we show that
contraction detects the end term in addition to \(W_m\). On the
\(m+3\) terminals before the last contraction,
\begin{equation}\label{eq:Econtract}
 p_{XY}^* E_{ab}=E_{ab}+M_{XY|ab},\qquad
 \sum_{a<b,\ a,b\ne X,Y}p_{XY}^*E_{ab}=(m+1)E_{XY}.
\end{equation}
Resolve the contracted pair into line and plane parts for the
first identity. For the second, the sum of all end tests, and
the sum through any fixed terminal, vanish since there are two
terminal leaves at each end. Excluding \(X,Y\) leaves \(E_{XY}\).
At a cut the four-terminal sum counts choices putting \(X,Y\)
on different paths, one other end per path. On either side of
the cut one chooses an outer terminal and a terminal next to
the cut. If the side has one vertex both terminals are forced.
The number of choices containing a specified terminal is odd
exactly at the outer end. Thus each of the \(m\) cuts contributes
\(E_{XY}\). The left side vanishes on ordinary \(m\)-input trees,
so distinguishes the extra term after contraction. All further
insertions and splits preserve the readings.
\end{proof}

\subsection{An odd number of letters outside the triples}

Suppose first that there are
\(q\ge7\) odd letters and no triple. For nonempty \(D\) choose
\(a\in D\). In \(T_{q+1}\) choose a sum \(f\) with
\begin{equation}\label{eq:pair}
       E_{a_0a_1}(f)=1,\qquad \Delta_{a_0a_1}f\in Q_{q+1}.
\end{equation}
Identify the two copies of \(a\), take the other members of \(D\)
as square inputs and leave the rest single. Denote the result
by \(h_{a,D}\). It lies in \(\ker\Pi\).

\begin{lemma}\label{lem:pair}
For each prescribed \(a\in D\), \(h_{a,D}\) is independent of
the choice in \eqref{eq:pair} and spans the profile kernel.
\end{lemma}
\begin{proof}
A difference has end test zero. The reduction to adjacent
insertion in Lemma~\ref{lem:merge} uses terms killed by \(\Delta\).
For the adjacent representative the split is in \(Q\), so the
shorter class is in \(Q_q\) and dies at a square slot.
For an arbitrary kernel element first merge all other pairs.
In making an end test zero with a second pair the added term
is killed by the difference for that second pair. The interchange
differences and modified insertions used on the current pair
are killed by its own difference. Thus the product of all
differences still gives zero in \(W\). Each adjacent merge removes
a split, injective on \(W\), and the assertion reduces to
\eqref{eq:pair} or to the zero-end case just proved.
\end{proof}

\begin{lemma}\label{lem:triple}
If \(k\ge1\) and \(m\ge3\) is odd, \(\Pi\) has rank \(b_m\) on
the profile and its kernel there has dimension at most one.
There is a sum \(g\) satisfying \eqref{eq:triple} below.
Inserting the other triples and then squaring the slots in \(D\)
gives an element of this kernel.
\end{lemma}
\begin{proof}
First construct \(g\in T_{m+2}\) with
\begin{equation}\label{eq:triple}
        E_{XY}(g)=1,\qquad p_{XY}g\ \text{zero on all tests}.
\end{equation}
Use Lemma~\ref{lem:insert} in \(T_{m+3}\) for a pair \(a,b\)
and reserve another actor \(y\). The quantity
\(E_{ab}+E_{ay}+E_{by}\) on the chosen sum is one,
since the last two contributions sum to \(E_{ay}\Delta_{ab}f=0\).
Make \(E_{ab}=0\) by an interchange involving \(y\), then reduce
to adjacent insertion modulo interchange differences and \(U_Z\).
The three-term quantity is unchanged. For \(U_Z\) at an end,
if \(y\) is at the opposite end two of the three orders
contribute, and otherwise none do. A segment containing all
three labels cannot occupy both ends here. The full
symmetrization on \(a,b,y\) still vanishes in \(W\), since each
adjustment is killed by it. Merge the adjacent pair to \(X\)
and write \(Y=y\). The three-term quantity becomes \(E_{XY}\),
and Lemma~\ref{lem:contract} gives \eqref{eq:triple}.
This construction works already for \(m=3\).

Insert the other pairs by separated insertion, then square the
slots in \(D\). This gives a kernel element. To compute the rank
of \(\Pi\), use the same reductions as for even \(m\). For the
last pair its interchange space is killed by contraction, which
is symmetric. The extra end term can be represented by \(g\)
and is invisible. This gives the upper bound \(b_m\) on the rank.

For the kernel bound, split each triple formally into a double
and a singleton. On its three distinct labels apply
\(1+\sigma+\sigma^2\) with \(\sigma\) a three-cycle. Identification
of all three is unchanged, and applying the double difference
after this sum gives the full six-term symmetrizer. The operations
on the different triples commute. Every original kernel element
therefore lifts to a kernel on \(q=m+2k\) letters without triples
with \(k+d\) doubles. Conversely identification sends that kernel
into the original one, by summing over the cosets of the pair
subgroups. This proves the bound by Lemma~\ref{lem:pair}.
Here identification preserves \(R\), since its defining generators
are stable under all linear substitutions of the letters.
\end{proof}

\section{One additional mark}\label{sec:mark}

A test using one more mark than the weight detects the kernel
directions. The construction for doubles is related to
\cite[Lemma~18.1]{ZG}. Here triples are allowed in arbitrary number.

\begin{proposition}\label{prop:boundary}
Suppose \(m\ge3\) is odd and \(d=m-1\). For every \(K_0\), the
representatives of \eqref{eq:pair} or \eqref{eq:triple}, with
the other pairs inserted as above, have nonzero image in \(\olL\).
Choosing one such vector for each \(K_0\) gives independent vectors.
\end{proposition}
\begin{proof}
Write \(c\) for the single letter and \(n=2s+k-1\) for the
weight. Here \(R\) is zero on full support. Use a doubled letter
\(b\) as initial square, different from the designated pair in
\eqref{eq:pair}. For \eqref{eq:triple} one may insert the extra
pairs successively around another doubled letter. Use three marks
per triple and two for every other letter, giving \(n+1\) marks.
Substitute each ordered product of marks in a group lift of the
bracket expression and take full support in \(M(n+1)\).

We specify the obstruction to this procedure detecting a class
of weight \(n\). If the source product were in \(\gamma_{n+1}\),
its full-support value would be a sum of polarizations of weight
\(n+1\) with all permutations within the blocks. This follows
by working in class \(n+1\), where each of the \(n+1\) leaves
must receive a single mark. The image of \(\gamma_n\) is abelian,
so the full-support projection and evaluation are additive there.
By Proposition~\ref{prop:list} we may test the resulting multilinear
terms in \(T_{n+1}\).

In each triple assign \(v\) to one terminal. Call the other two
terminals in each block active. Give the output value \(v\).
Join the active pairs in a single alternating circuit by a
second matching, and use this matching for the test of
Lemma~\ref{lem:paths}. It kills the block symmetrizations.
For a fixed assignment, equal active colors in one block give
cancellation by a transposition. If every active pair has distinct
colors, interchanging both ends in all blocks exchanges \(p,t\)
globally and preserves the reading. This again pairs the terms.

For a nonzero contribution \(c\) must supply both marks.
On the elementary abelian normal closure of the initial square,
the conjugation differences satisfy
\(\Delta_{ab}=\Delta_a+\Delta_b+\Delta_a\Delta_b\), with subscripts
here denoting group elements. Hence \(c\) supplies two consecutive
actions in the prescribed order. The other inputs contribute only
their lowest terms. A square on two marks is their bracket.
If the active vectors of a block are \(A_0,A_1\), a square gives
\(\omega(A_0,A_1)v\), and a triple gives
\[
 \omega(A_0,A_1)\mathcal T,\qquad
 \mathcal T=v\otimes v+p\otimes t+t\otimes p .
\]
One of \(v,A_0,A_1\) goes into the ordinary slot and the
other two form a bracket. Each extra separated insertion now
contracts to the old action by Lemma~\ref{lem:contract}.

The initial and output vectors are \(v\). Apart from the special
pair and the ordered pair at \(c\), all actors are projections
\(M_v\). For the ordinary special pair sum its two orders. For a
triple the additional \(v\otimes v\) term gives zero.
A projection at either outside end gives zero. If the \(c\)
pair is outside the special pair, the two orders cancel.
When the special pair occupies the ends, with vectors \(A_0,A_1\)
and \(c\)-vectors \(C_0,C_1\), the reading is
\[
 \omega(A_0,C_0)\omega(C_1,A_1)+
 \omega(A_1,C_0)\omega(C_1,A_0)
 =\omega(A_0,A_1)\omega(C_0,C_1).
\]
This computation also holds with no intervening projections.
Thus we obtain the end test multiplied by the product of all
active inner products. Fixing one edge of the alternating circuit
leaves exactly one contributing assignment. The result is one.
A different triple set requires three marks in a two-mark block,
so its reading is zero.
\end{proof}

We record a version with no triples. If \(1\le d<q\), give two
marks to each letter of a set \(A\) of size \(d+1\) and one mark
to the remaining letters. In the preceding test the single marked
letters take value \(v\). If available choose one of them as initial
letter. Otherwise use the initial square. The same proof gives
\begin{equation}\label{eq:face}
                     h_{a,D}\longmapsto [D\subset A].
\end{equation}
The unique member of \(A\setminus D\) supplies the two
ordered actions. When \(D\not\subset A\) a single mark is requested
twice. If \(d=1\) these tests kill \(R\) in weight \(q+1\).
In the only possible nonzero case \(x\in A\) at least one of
\(b,c'\) is outside \(A\). By symmetry in \(b,c'\) start
\(t_x(b,c')\) with that letter. The doubled \(x\) cannot occupy
both ends after appending the remaining letters. For \(d=2\) they kill
\(R\) in weight \(q+2\) since its generators have a triple.
In higher weights \(R\) has no part on this support.

\begin{lemma}\label{lem:deriv}
For odd \(m\ge3\) the kernel in each profile with repetitions
and \(d<m\) is a line. Write \(h_D\) for its nonzero member with
\(K_0\) understood. In the case \(k=0\) this notation is used
only for \(d\ge1\). For \(i\in M\setminus D\),
\[
                          \partial_i h_D=h_{D\cup\{i\}}
\]
if \(d+1<m\). For \(i\in K_0\cup D\), \(\partial_i h_D=0\)
when \(k>0\) or \(d\ge2\).
\end{lemma}
\begin{proof}
The operators \(\partial_i\) preserve \(R\) on these supports.
For \(t_a(b,c')\) the change at \(a\) gives the six-term sum on
\(A,A^2,C'\). A change at a tail is zero by centralization.
For a change at \(b\) or \(c'\), use symmetry to make it an
actor and slide \(U_Z\) to the last position as in
Lemma~\ref{lem:merge}. On \(r_i\) the change at the tripled
letter gives four occurrences and the other changes vanish
modulo \(R\) by Lemma~\ref{lem:ideal}.
Thus the derivations descend.

Choose the representative \eqref{eq:triple} with all extra
insertions made before assigning squares to the letters in \(D\).
For \(k=0\) use \eqref{eq:pair} with any fixed \(a\in D\).
A change at a single letter gives exactly the construction with
that letter squared. The end test and the kernel condition do
not depend on the choice of the initial terminal outside the
special pair. We can therefore continue up to Proposition~\ref{prop:boundary}.
This proves nonvanishing downwards and uniqueness by
Lemmas~\ref{lem:pair} and \ref{lem:triple}. A change at a tripled
letter has four occurrences. At a doubled letter choose a square
slot, using a different special pair if \(k=0,\ d\ge2\).
\end{proof}

\section{Relations among the doubled sets}\label{sec:faces}

We first use \(q\ge7\) odd generators and no triples.
For a nonempty doubled set \(D\) write \(h_D\) as above, also for
the full doubled set if its kernel is nonzero. In that case
Lemma~\ref{lem:pair} gives the same generator for every prescribed
last pair. If the kernel is zero put \(h_D=0\).
For \(B\subsetneq\{1,\ldots,q\}\) put
\[
                       O_B=\sum_{j\notin B}h_{B\cup\{j\}} .
\]
We prove \(O_B=0\) for \(q\equiv3\pmod4\), and for nonempty \(B\)
when \(q\equiv1\pmod4\). We give the group arguments in detail
because a relation obtained after making a normal closure abelian
may have nonzero corrections in the free group.

For a letter \(l\) write \(N_l\) for its normal closure.
In a nilpotent quotient, \(N_l^2\) is generated by commutator
trees with an \(l^2\) leaf or at least two \(l\) leaves, allowing
one-leaf trees. These generate a normal subgroup, since one
may append any generator. The quotient makes the conjugates of
\(l\) commuting involutions. Conversely the indicated trees vanish
modulo \(N_l^2\). Likewise \(N_l'\) uses just the trees with at
least two \(l\) leaves. For either family, or a union for two
letters, the subgroup generated by trees covering a given set is
normal. Modulo those also covering one more letter, every generator
agrees with its deletion at that letter. Iterating shows that a
product killed by all deletions can be expressed entirely with
full-support trees of the family.

\subsection{One doubled letter}

\begin{proposition}\label{prop:one}
If \(q\equiv3\pmod4\), then \(O_\varnothing=0\). The span of
the \(q\) vectors \(h_{\{i\}}\) has dimension \(q-1\).
\end{proposition}
\begin{proof}
Fix \(l\) as initial. By Proposition~\ref{prop:data}, \(c_q=0\)
in the enlarged space. Hence some dependence among contextual
cubic sums on the \(q-1\) actors uses an odd number of full sums.
Differences of two full sums change the count by an even
number. Following the norm construction of \cite[\S19]{ZG}, work
in \(N_l/N_l^2\). For a segment use the ordered product \(g\)
of its actors and the operator \((g-1)^3\) for conjugation.
Apply all deletion differences on the segment. Use single
conjugation differences for the context. The result is zero,
and its first list degree is the prescribed contextual cubic.
Summing gives zero in degree \(q-1\) already in formal lists.

In degree \(q\) just one actor \(i\) is repeated. Lift its lists
to a product \(U_i\) of ordinary group commutators starting at
\(l\). Thus
\[
                  \prod_{i\ne l}U_i\in N_l^2\gamma_{q+2}.
\]
In the lists of \(U_i\), split the two \(i\)'s formally. Their
end test is one. A proper context cannot contribute. In a full
sum the two occurrences must start the first and end the last
column. Each of the \(q-2\) remaining positions has two choices,
and the middle column cannot be empty, giving \(2^{q-2}-1\).

Use the full-support description of \(N_l^2\) in class \(q+1\).
Only trees of weight \(q+1\) with \(l\) doubled, or an \(l^2\)
leaf of weight two, remain. Expand the latter as adjacent actions.
There is therefore a term \(U_l\) with just \(l\) doubled such that
\begin{equation}\label{eq:allone}
                            \sum_i U_i=0
                \quad\text{in }\gr_{q+1}B_q .
\end{equation}
Polarizing separately in \(T_{q+1}\) gives \(\Delta_i U_i=0\),
where the notation refers to the lists before identification.
By Lemma~\ref{lem:pair} the images modulo \(R\) for \(i\ne l\)
are \(h_{\{i\}}\). The image for \(l\) is either zero or
\(h_{\{l\}}\). The pair tests \eqref{eq:face} force the coefficients
of every relation to be equal. This proves both assertions.
\end{proof}

\subsection{Two abelian normal closures}

Suppose \(q\ge9,\ q\equiv1\pmod4\). Fix distinct letters \(i,l,u\).
Work first modulo \(N_l'N_u'\). On the abelian group \(N_l\)
in this quotient write \(\Delta_g\) for conjugation by \(g\)
minus the identity. Put \(v'=\Delta_u,\ x=\Delta_i,\ N=\Delta_{i^2}\)
and \(a=\Delta_h\) for an arbitrary group element \(h\).

\begin{lemma}\label{lem:mixed}
Writing \(v'\) as \(b\) in operator products, we have
\begin{equation}\label{eq:mixed}
 U(b,N,a)=\Sigma(b,N,a)+baNa+abNa+abaN+Nabaa+abNaa=0 .
\end{equation}
\end{lemma}
\begin{proof}
We give the finite calculation for the identity in
\cite[\S20]{ZG}. The first \(b\) takes values in the intersection
of the two normal closures, so \(bPb=0\) for any word of operators
\(P\). The fourth-power norm of \(1+T\) gives \(T^3+2T=0\)
on this module of exponent dividing four. Hence \(2b=0\).
Before \(b\) one can compute on the quotient modulo two, and after
\(b\) on the two-torsion. In particular \(N\) may be replaced by
\(x^2\).

Take the binary associative algebra on \(a,x\) with all words of
length nine set to zero. For each product \(g\) of at most four
factors \(1+a,1+x\), impose \((g-1)^3=0\) and close the rows under
left and right multiplication by both letters. The \(511\) words
leave dimension \(19\), with all words of length eight zero.
The truncation is valid on both modules. In the actual action
the eighth power of the augmentation ideal generated by \(a,x\)
therefore equals its ninth. The augmentation ideal of a finite
\(2\)-group over \(\F\) is nilpotent, by induction on the quotient
by a central involution, whose difference from one generates a
square-zero ideal. Thus the eighth power vanishes.

Use the resulting \(19^2\) coordinates \(P b Q\). Write \(d=g-1\).
Comparing the norms of \((1+b)g\) and \(g\) gives the rows
\[
                     d^2 b g+d b g d+b g d^2=0 .
\]
Include left and right multiples and replace \(b\) by
\(z^{-1}bz\) for \(z=1+a,1+x\), since conjugates of \(u\) have
the same normal closure. To check the calculation, reduce each
side of \(b\) in the first quotient, row reduce, and apply the
six closure maps to each newly retained row until no pivot is
added. The remaining dimension is \(45\). The vector in
\eqref{eq:mixed} with \(N=x^2\) reduces to zero.
\end{proof}

\begin{lemma}\label{lem:partial}
There is a full-support product \(z\in\gamma_{q+2}\) lying in
\(N_l'N_u'\gamma_{q+3}\) whose image in \(\olL\) is
\[
                       \sum_{j\notin\{i,l,u\}}h_{\{i,j\}} .
\]
For every profile in this sum its chosen lift has zero
polarization in \(T_{q+2}\).
\end{lemma}
\begin{proof}
Let \(Z_1,\ldots,Z_r\), \(r=q-3\), be the remaining letters.
In \eqref{eq:mixed} substitute for \(a\) the difference from one
of their ordered product. Apply the deletion differences in the
\(Z\)'s. Give \(N\) for the moment a single formal label.
The component using each actor once is a sum \(f\) in \(T_q\),
with initial \(l\). Splitting \(N\) into a bracket gives zero in
\(T_{q+1}\). In fact in the marked group the square of the product
of the two new marks is their bracket, and full support extracts
precisely this split from the identity. Thus \(f\in Q_q=0\).

We need its class before imposing the common full cubic.
Order the actors \(N<b<Z_1<\cdots<Z_r\).
We give the calculation of \(L_0(f)\) at all lengths.
For each of the eleven monomials of \eqref{eq:mixed} distribute
the \(Z\)'s onto the occurrences of \(a\), preserving order within
each occurrence and using all occurrences. To count the comparisons
in \(L_0\), prescribe the two ends and the two adjacent interior
positions. Choose which of \(N,b\) are among these four, and put
the \(j\) remaining prescribed \(Z\)'s, in increasing label order,
into any of the occurrences of \(a\). Here \(2\le j\le4\).
Sort the resulting positions in list order. Retain a choice only
if the comparison holds and the fixed letters do not violate the
end or adjacency requirements.

Use inclusion and exclusion on occurrences of \(a\) still empty.
For each of the \(j+1\) gaps in label order, count the allowed
occurrences for one further label. Its position must be between
the two ends and outside the open interval between the interior
positions. A gap with odd count contributes \(1/(1+z)\) and one
with even count contributes \(1\), since successive labels choose
independently. Thus a choice with \(e\) odd counts contributes
\(z^j(1+z)^{8-e}\) after multiplying the series by
\(1+z^8\). The six permutations in \(\Sigma\) in lexicographic
order for \(b<N<a\), followed by the other terms as printed,
give the following numerator coefficients. We encode
\(\sum c_j z^j\) by \(\sum c_j2^j\) with \(c_j\in\{0,1\}\).
\[
           0,\ 0,\ 0,\ 0,\ 1020,\ 1020,\ 1020,\ 204,\
                   1020,\ 680,\ 408 .
\]
Their binary sum represents \(z^2+\cdots+z^9\). Dividing gives
\(z^2/(1+z)\), so \(L_0(f)=1\). This finite enumeration is the
comparison calculation of \cite[Appendix~A.9]{ZG}. As a check
at \(q=9\), direct list elimination gives dimensions \(492,493\)
for \(T_9,T_9^+\), and \(f\) reduces to \(0,c_9\) respectively.

By \eqref{eq:scalar}, \(f=c_q\) in \(T_q^+\). Express \(f\) by
contextual cubic sums with an odd number of full sums. Lift these
sums to deleted group norms as in Proposition~\ref{prop:one}, with
\(N\) again the difference for \(i^2\). Each expression involves
\(b\), so the binary norm calculation applies. For a norm containing
\(b\) subtract the value with \(u\) deleted. The linear correction
\(2T\) disappears. Addition to \eqref{eq:mixed} cancels the
component of total weight \(q+1\).

At the next weight only a \(Z_j\) can be doubled. A second \(N\)
costs two degrees and a second \(b\) gives zero. For each repeated
letter the end test from the norms is one as before. In the
mixed expression the only contributions with both ends repeated
come from \(abNa,abNaa\). The numbers are \(1,2^{r-1}-1\)
respectively, since in the second case the middle sublist must be
nonempty. They cancel. Replace each resulting list by its group
commutator, with initial \(l\) and the \(i^2\) input retained.
Their product \(z\) belongs to \(N_l'N_u'\gamma_{q+3}\).
The operator equality holds in the quotient, and all omitted
terms have weight at least \(q+3\).

Now allocate two independent marks each to \(i,Z_j\), one to
each other letter. Both normal closures are abelian and only
the indicated profile can cover the marks. This proves the last
assertion. On restoring \(i\) to a single formal slot, the
difference for the \(Z_j\)-pair therefore vanishes after a split
at \(i\). It belongs to \(Q_{q+1}\) by injectivity on \(W\).
The end test is one, giving \eqref{eq:pair}.
\end{proof}

\subsection{Lifting the relation}

\begin{proposition}\label{prop:star}
For \(q\ge9,\ q\equiv1\pmod4\) we have \(O_{\{i\}}=0\) for each \(i\).
\end{proposition}
\begin{proof}
We work on full support in \(\gamma_{q+1}/\gamma_{q+3}\), a binary
space by Lemma~\ref{lem:filtration}. Let \(Y\) be the subspace in
weight \(q+2\) spanned by the part of \(R\) there and by all trees
in which \(l\) or \(u\) repeats. Work modulo \(Y\).
By the description of \(N_l'N_u'\), the product \(z\) of
Lemma~\ref{lem:partial} is represented by trees of weights
\(q+1,q+2\) with such a repetition. Only the first weight needs
attention.

\paragraph{The terms of weight \(q+1\).}
Separate the sums with \(l\) doubled and \(u\) doubled. Take the
first as an expression on \(q+1\) distinct letters, with two to
be identified with \(l\). Its value in the two-factor space
modulo \(Y\) depends only on its class in \(T_{q+1}\).
An error before identification has a full-support expansion
in weight \(q+2\) by Lemma~\ref{lem:sub} and afterwards repeats
\(l\). Interchange differences can be lifted by a word divided
by its renamed word. Thus \(S\) is killed. The same holds for \(u\).

The two sums cancel in weight \(q+1\). Polarizing there in
\(T_{q+1}\) gives \(\Delta f=0\) separately for each sum.
As \(q+1\equiv2\pmod4\), \(B+L_0\) descends by \eqref{eq:scalar},
and \(E=(B+L_0)\Delta\) for the two smallest labels.
Thus \(E(f)=0\). Also \(J\cap\ker\Delta=S\), by
\eqref{eq:join} and \(Q_q=0\). It follows that \(f\bmod S\)
is the modified insertion \(U_Z\) of a shorter sum \(h\) on
\(q-1\) letters. It is uniquely determined by its class
in \(K/J\), and \(U_Z\) gives that class with difference zero.
Denote its two-factor value by \(T_l(h)\), and similarly by
\(T_u(h)\). We can change the initial letter and insert on a
bracket subtree \(H\). In each case the difference is zero by
the six-term relation, the end test is zero, and contraction
recovers \(h\) by \(\sum_j M_{e_j}M_H M_{e_j}=M_H\).
For the end test choose an initial leaf outside the subtree.
Contraction kills interchange sums by symmetry. It also kills
adjacencies since \(\sum_j M_{e_j}^2=0\), as is seen on each basis
color. It therefore recovers the class modulo \(J\) under the
isomorphism of Proposition~\ref{prop:data}. These assertions apply
when the insertion does not occupy the whole list, as below.

\paragraph{Reduction to the first two letters.}
We claim \(T_l([P,H])=0\) when \(P,H\) have \(p\ge3,\ h'\ge2\)
leaves, \(p+h'=q-1\). Expand \(P\) into combs and use group lifts.
Consider
\begin{equation}\label{eq:change}
               [P,lH,lH,lH]\,[P,l,l,l]^{-1}.
\end{equation}
By \eqref{eq:short} and Lemma~\ref{lem:sub}, the unvaried triple
has a deeper expression of weight at least \(p+5\), using the
initial segment and the last two letters of \(P\) as the three
inputs. The change has weight at least
\(p+5+h'-1=q+3\).

In the direct expansion of \eqref{eq:change}, first give the
three slots independent letters \(l_j,H_j\). Deletion separates
terms using at least one input in each slot and at least one
\(H_j\). With a single \(H\) the leading terms are precisely
the three terms of the modified insertion. Errors one weight
higher still contain two \(l\)'s, hence lie in \(Y\).
Two \(H\)'s can contribute only for \(h'=2\), with leading sum
\(P(H^2 L'+HL'H+L'H^2)\), where \(L'\) denotes the action of \(l\)
and \(H\) here denotes the action of its leading class.
This expression is additive in the degree-two input by the
six-term relation. Degree two is spanned by squares, and replacing
that input by a square gives four occurrences of one letter.
Lemma~\ref{lem:four} gives zero modulo \(R\). Three \(H\)'s have
excess weight. This proves the claim.

It follows that \(T_l\) kills the second derived ideal on the
shorter multilinear space. For a bracket of two derived terms at
least one has three leaves, and further brackets distribute by
Jacobi. Consequently all actors following the first two letters
of a comb commute in this quotient. The first pair is unordered
and satisfies the triangle relation. The images are represented
by the group lifts of \(t_l(b,c')\) followed by all remaining
letters once, indexed by the edge \(bc'\) on the letters other
than \(l\).

\paragraph{Common edges.}
For \(b,c'\) outside \(\{l,u\}\) the two lifts of the same edge
agree modulo \(Y\). Compare first \(t_l(b,c')U\) and
\(t_u(b,c')L'\) on four letters, with \(U\) the action of \(u\).
By \eqref{eq:t} their group difference lies in weight six.
In the weight-six expansion consider a profile in which both
\(l,u\) occur once. Its polarization is zero. On assigning
six marks according to that profile each of the original lifts
already repeats a singly marked letter, so vanishes. Append the
remaining tail. The polarization stays zero by splitting at the
output. For two doubles append first two letters, reaching a
six-letter support with even \(m=6\). For a triple append first
three, reaching seven letters with \(m=6\). In both cases
Lemma~\ref{lem:even} gives injectivity modulo \(R\).
For two doubled letters its proof applies on six letters since
all merges start with at least seven inputs. The tails exist because
\(q\ge9\). Further bracketing preserves \(R\). Terms already
repeating \(l\) or \(u\) land in \(Y\).

Choose a common vertex in the two graphs. Edges through it span
by the triangle relations, and the common edges agree. The total
dimension is at most \(q-1\). The projection onto weight \(q+1\)
contains the whole edge space of Theorem~\ref{thm:ideal}, since
the missing edge \(lu\) is a sum of two others. This projection
is therefore injective on the span. The cancellation in the
lower weight holds in the two-factor space modulo \(Y\), proving
\(z\in Y\bmod\gamma_{q+3}\).

\paragraph{The relation space.}
Polarize the resulting weight-\((q+2)\) expression separately
by profiles. The terms in \(z\) were invisible. A triple has
\(m=q-1\) even and contributes no kernel modulo \(R\).
The only remaining correction terms are double pairs meeting
\(\{l,u\}\). Thus there is an actual relation on the \(h_{\{a,b\}}\)
with coefficient one at \(ij\) for \(j\notin\{i,l,u\}\).
By \eqref{eq:face} the coefficients sum to zero on every triangle.
Such an edge function has the form \(a_x+a_y\) on \(xy\), as
one sees by fixing a vertex. Since \(q\) is odd we may uniquely
choose \(\sum a_x=0\). A nonzero permutation-invariant subspace
of this even-sum space contains a vector with two unequal entries.
Taking their transposition difference and permuting gives the
whole space. The relation space is invariant and nonzero. It
therefore contains every vertex star, as asserted.
\end{proof}

\begin{corollary}\label{cor:allfaces}
For \(q\equiv3\pmod4\) all \(O_B\) vanish. For \(q\equiv1\pmod4\)
all \(O_B\) with \(B\ne\varnothing\) vanish.
\end{corollary}
\begin{proof}
Start from Proposition~\ref{prop:one} or \ref{prop:star}.
To enlarge the fixed set, substitute squares simultaneously for
the additional letters. Read the component with weight raised
by the number of substitutions. All errors from higher weights
use every letter by Lemma~\ref{lem:sub} and miss that component.
A term already doubling one of the additional letters also
misses it. The other terms give the indicated representatives
with those inputs squared. A correction in \(R\) stays in \(R\)
at the required weight. For a repeated letter the weight is too
high, for a tail this follows from centralization, and for a
single letter in \(t_a(b,c)\) use symmetry and slide \(U_Z\)
as in Lemma~\ref{lem:merge}.
\end{proof}

\section{Dimensions on a fixed support}\label{sec:count}

\begin{proposition}\label{prop:count}
Fix \(K_0\) with odd \(m\ge3\). For \(k>0,\ 0\le d\le m\), or
\(k=0,\ 2\le d\le m\), the kernel of \(\Pi\) on the sum of the
profile spaces with this \(K_0,d\) has dimension \(\binom{m-1}d\).
The contributions from distinct \(K_0\)'s in the same weight are
independent.
\end{proposition}
\begin{proof}
For \(k>0\) split every triple into a double and a singleton as
in Lemma~\ref{lem:triple}. On the \(q=s+k\) letters let \(B\)
consist of the \(k\) new doubles and \(d-1\) ordinary doubles,
where \(d\ge1\). In the relation \(O_B=0\) identify the two
parts of each triple. Adding a double at a singleton belonging
to such a pair now gives four occurrences and vanishes.
Each other summand maps to the corresponding \(h_D\) when
\(d<m\): the cyclic sums in Lemma~\ref{lem:triple} give
surjectivity on the profile kernel, and the target is nonzero
by Lemma~\ref{lem:deriv}. For \(d=m\) this argument applies
if the target is nonzero, leading to a single-term relation,
a contradiction. For \(k=0\) use Corollary~\ref{cor:allfaces}
directly, including \(d=m\).

Fix \(a\in M\). The resulting relations express every \(h_D\)
with \(a\in D\) as a sum with \(a\) omitted. For \(d=0\) there
is only one candidate. For \(d<m\) apply all the \(\partial_i\)
with \(i\in M\setminus(D\cup\{a\})\) to a relation among the
remaining candidates. By Lemma~\ref{lem:deriv} only the term for
\(D\) survives, giving the nonzero class of
Proposition~\ref{prop:boundary}.

For simultaneous independence at weight \(n\), take the largest
\(k\) in a kernel relation. The number of derivations used is
\(m-1-d=2s-n+k-1\). Any smaller \(k'\) with a kernel has
\(k'\le k-2\) by parity. A surviving term would require at
least \(m'+1\) doubles, which is impossible. At the boundary
\(d'=m'-1\), squaring the last singleton in the representative
gives an element of the fully doubled kernel by
Lemmas~\ref{lem:pair} and \ref{lem:triple}. That kernel has just
been shown to vanish. For the same \(k\)
use the independent readings of Proposition~\ref{prop:boundary}
to separate the triple sets. The case of one doubled letter cannot
coexist with a larger \(k\) at its weight. This proves the claim.
\end{proof}

\subsection{One remaining letter}

\begin{proposition}\label{prop:top}
In weight \(3s-2\) the profiles with one single letter and all
others tripled contribute \(s\) independent kernel elements.
The dimension in this weight is \(\binom{s+1}2\).
There are no higher full-support factors.
\end{proposition}
\begin{proof}
Consider \(m=1\), allowing the remaining letter to be single or
double. After the ordinary merges, take that letter or its square
as initial input. For each of the \(k\) pairs \(x,\wh x\) the
space \(J\) evaluates to zero as in Lemma~\ref{lem:even}.
With at least three pairs, separated insertion reduces the number
of pairs by one. For each generator of a remaining \(J\) the
insertion position may be chosen outside that pair, since the
operation modulo the removed \(J\) is independent of position.
For two pairs only the two alternating orders survive. The cubic
sum of an alternating list on four distinct actors, after the
pair identifications and the removal of adjacent terms, gives
their sum. Distributing the four positions over three
nonempty columns gives each alternating order with odd
multiplicity. This leaves at most one dimension.

The contraction over all pairs has two terminals. In the original
basis it is a scalar multiple of the identity tensor by the color
sum rule and color symmetry. With both terminals set to \(v\)
every plane path closes, giving zero. Since \((v,v)=1\), the tensor
is zero. This applies also after splitting the last letter.
Thus the whole space is in the polarization kernel.
If that letter is doubled, refine the triples to give \(2s-1\)
letters as in Lemma~\ref{lem:triple}. Take as \(B\) the \(s-1\)
doubled parts of the triples. After identification \(O_B=0\)
has only one possible surviving term, so the kernel is zero.
This proves vanishing in weight \(3s-1\).
In weight \(3s\) only a tripled profile could remain. Removing
the last leaf of a comb gives the preceding zero component on
the same support. Higher weights vanish by Lemma~\ref{lem:four}.

For a single remaining letter \(c\), write the others as
\(x,y,z_1,\ldots,z_l\). Take the word
\begin{equation}\label{eq:top}
        [x^2,z_1,\ldots,z_l,y,z_l^2,\ldots,z_1^2,c,y^2,x].
\end{equation}
In the test of Proposition~\ref{prop:boundary} use two marks for
\(c\), three for all others. The argument killing terms one
weight higher is unchanged. At \(c\) use
\([u,ab]=[u,b][u,a][u,a,b]\). To cover both marks requires
the last term, since any cross term from two copies of the
prefix exceeds the available weight. Thus only the lowest terms
at the other slots are needed. Each triple contributes its
active inner product times \(\mathcal T\), also at the initial
square and final \(x\). Contract the \(z\)'s from inside out.
For the ordered \(c\)-colors \(p,t\), the \(v\)-output of
\([x^2,y,c,y^2,x]\) has matrix
\[
                   \begin{pmatrix}0&0&0\\0&0&1\\1&1&0\end{pmatrix},
\]
where the two \(x\)-slots index rows and the two \(y\)-slots
columns in the order \((v,v),(p,t),(t,p)\).
The sum is one, also for \(t,p\), and zero for equal colors.
These entries follow by the five successive brackets after the
initial slot, counting \(c\) twice. Hence the circuit gives one.
A different single letter would require three marks at \(c\)
and gives zero. This proves independence. The other profiles at
this weight have \(m=d=2\) and contribute \(\binom s2\) dimensions
by Lemma~\ref{lem:even}, all seen by polarization.
\end{proof}

\subsection{The six smallest supports}

\begin{lemma}\label{lem:small}
For \(s\le6\) the full-support rows beginning at weight \(s\) are
as follows, with zero tails omitted.
\begin{center}\normalfont\small
\begin{tabular}{@{}crl@{}}
\toprule
\(s\)&\(e_s\)&\((f_{s,s},f_{s,s+1},\ldots)\)\\ \midrule
1&2&2\\
2&8&1, 2, 3, 2\\
3&39&2, 8, 15, 8, 6\\
4&210&5, 27, 52, 56, 40, 20, 10\\
5&1198&14, 79, 181, 264, 281, 214, 110, 40, 15\\
6&6941&35, 215, 621, 1144, 1491, 1434, 1061, 604, 245, 70, 21\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
Use the upper calculation on six generators in \cite[\S\S3--4]{SH}.
Below weight seven record for each name the union of the supports
of its two defining inputs, with a square using the same input
twice. Subsequently the retained columns for a factor are brackets
of retained names of the preceding factor with generators. Again
take unions. The first six counts for the series \(D\) are
\(6,21,70,280,819,1449\). The remaining counts through the first
zero are
\[
          2261,\ 2805,\ 3130,\ 2925,\ 2094,\ 1301,\ 694,\ 245,\
          70,\ 21,\ 0 .
\]
Their combined sum is \(18191\). By the independent lower bound
of \cite[\S7]{SH} the sum of the actual dimensions equals this
upper bound. Each actual dimension is bounded above by the length
of its retained list, so equality holds separately for each factor.
Thus each retained list used in this sum is a basis. A deletion fixes or kills each basis vector according
to the recorded support. Counting the names on all \(63\) nonempty
subsets, and transferring each generator square back to the first
ordinary factor, gives the table. This calculation also certifies
the rank-six coordinates used in Section~\ref{sec:seven}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:layers}]
For \(s\le6\) substitute the rows of Lemma~\ref{lem:small}.
For \(s\ge7\), Theorem~\ref{thm:ideal} supplies the two terms
outside the sum. In \(\olL\) the multilinear profile contributes
\(b_s+\delta_s\). For even \(m\ge2\) use Lemma~\ref{lem:even}.
For odd \(m\ge3\) the polarized ranks are \(\binom md b_m\)
per fixed triple set. Proposition~\ref{prop:count} accounts for
the kernel except when just one letter is doubled. There
Proposition~\ref{prop:one} gives \(m-1\) extra dimensions when
\(m\equiv3\pmod4\), and the \(T_{m+1}\) polarizations in
Lemma~\ref{lem:even} give \(m\) when \(m\equiv1\pmod4\).
Proposition~\ref{prop:top} accounts for \(m=1,0\). The choice of
triple set gives \(\binom sk\).

To sum over \(d\), temporarily use the usual even or odd rule also
for the two exceptional profiles with no triples. For a fixed triple
set the sum becomes
\[
  2^m b_m+
  \begin{cases}
  2^m & m\ge4\text{ even},\\
  2^{m-1}&m\text{ odd},\\
  0&m=0,2
  \end{cases}
  =2^m P_m/2.
\]
This uses \(P_m\equiv m\bmod2\). With \(\lambda_\pm=1\pm\sqrt2\)
we have \(P_m=(\lambda_+^m-\lambda_-^m)/(2\sqrt2)\) and
\(1+2\lambda_\pm=\lambda_\pm^2\). Summing over the choices of
triple set gives \(P_{2s}/2\). The two corrections for \(s\ge4\)
sum to \(\delta_s-1+[s\equiv1\pmod4]=-[s=4]\).
Adding \(2s-1\) and using the first three rows gives the asserted
value of \(e_s\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Nilpotence and the support decomposition give
\(N_r=\sum_{s=1}^r\binom rs e_s\).
The Pell contribution has bases \(1+\lambda_\pm^2=4\pm2\sqrt2\).
The binomial sum of \(2s-1\) over nonempty supports is
\((r-1)2^r+1\). The three exceptional supports give the remaining
terms.
\end{proof}

\section{A separate computation in rank seven}\label{sec:seven}

The rank-seven verification is independent of the general factor
formula. It uses the two algorithms of \cite{SH}, the local argument of
Proposition~\ref{prop:one} in weight eight and separate tests
in weight thirteen. In particular it uses neither the lifting of
the star relation nor the general dimension count for odd \(m\).

\subsection{The upper bound}

Use the collection of Lemma~\ref{lem:short} on seven letters
\(b_0,\ldots,b_6\) through weight six. The numbers of names of
successive weights are \(7,28,112,518,1806,4004\).
For \(n\ge3\) work on \(A_n=\gamma_n/\gamma_{n+2}\) as in
\cite[\S4]{SH}. Present \(A_{n+1}\) on the columns \([u,b_i]\)
for the current spanning list \(u\) of \(A_n\). Put first the
columns from the deeper part of the current list. Their images
span \(\gamma_{n+2}/\gamma_{n+3}\). Bracketing is linear here,
and the difference under \(\beta_y:b_0\mapsto b_0 y^2\) maps
relations one section higher, for \(y=b_0,b_1\).
For precision, if \(u\in\gamma_{n-1},\ w=u^{-1}\beta_y(u)\) and
\(n\ge4\), the difference on \([u,x]\) in \(A_{n+1}\) is
\[
 [w,x]+[x=b_0]\big([u,y,y]+[u,y,y,y]+[w,y,y]+[u,x,y,y]\big).
\]
This is \cite[eq.~(5)]{SH}. Its proof uses only the fourth-power
law and the weight inequalities, independently of the number
of generators. Apply the formula to each old column minus its
expression in the retained list. Close the resulting rows under
the cycle of the seven letters, deletion of \(b_0\), and
\(b_0\mapsto b_0b_1\). The initial sections \(A_3,A_4,A_5\) and
the substitution tables are read from the collection through
weight six. Binary elimination retains the earlier columns first.
Only the number retained from the deeper part contributes a new
factor bound. The first zero is at weight twenty.
After moving the seven squares the sum is \(123047\).
The individual bounds are given in Proposition~\ref{prop:seven}
with the entry in weight eight replaced by \(11892\).

For the correction take the six actors \(1,\ldots,6\), with
initial letter \(0\). Form binary rows on the \(720\) permutations
by expanding contextual cubics, with one extra bit indicating a
full cubic. A sum with just the extra bit nonzero gives the
dependence in Proposition~\ref{prop:one}. In the supplied
dependence there are \(290\) rows, five full. For each segment
expand the cube of the ordered product minus one over every
deletion of its letters, summing over the deletions, and truncate
at total actor length seven, including the two contexts.
The length-six sum is zero. The length-seven sums by repeated
letter have
\[
                1068,\quad1073,\quad1201,\quad1175,\quad1188,\quad1125
\]
terms with odd coefficient. Splitting the repeated letter and
reducing the interchange difference by the cubic rows gives zero
in \(T_8\) in each case. All six end readings are one.
A second elimination gives a dependence with \(324\) rows and
the same readings. The ordered tests \eqref{eq:face} on all
\(21\) pairs give the incidence columns for both dependences.
When the initial letter is doubled in the test, use the term
\([a,c,b]\) in \([ab,c]\) to take both marks.

The initial-letter correction in \eqref{eq:allone} is necessary
in the group. With it the seven possible extra classes modulo
\(R\) span at most six dimensions. The visible rank is at most
\(7\cdot84\) by Lemma~\ref{lem:even} and the edge rank at most
six by Proposition~\ref{prop:Redges}. Hence full support has rank
at most \(600\). Proper supports give \(11291\) by
Lemma~\ref{lem:small}, so the new upper bound is \(11891\).

\subsection{The affine lower bound}

We give details of the change of parameters in the cubic criterion
of \cite[\S5]{SH}. Let \(A=\F1\oplus J\) be an associative algebra
generated by \(X_0,\ldots,X_6\in J\), with \(J^{21}=0\).
Put \(x_i=1+X_i,\ X=X_0,\ H=\langle x_i\rangle\).
Assume that permutations, inversion of \(x_0\), and
\(x_0\mapsto x_0 x_1\) induce automorphisms, and that \(x_i^*=x_i^{-1}\)
defines an anti-involution. Require
\begin{equation}\label{eq:criterion}
 X^3=0,\qquad XaX^2=X^2aX,\qquad
 X^2p'+Xp'X+p'X^2=0\quad(p'=a+a^*,\ a\in A).
\end{equation}

\begin{lemma}\label{lem:cubic}
Under these conditions \((g-1)^3=0\) for every \(g\in H\).
\end{lemma}
\begin{proof}
An odd word has at least one odd exponent sum. The argument
of \cite[\S5.1]{SH} moves any such word into \(x_0\gamma_{11}(H)\).
Here are the details of the range. The elementary operations reduce
its exponent vector modulo four to the first unit vector, since
each \(x_i^4=1\). For \(n\ge2\) let \(V_n\) be the subgroup of
\(\gr_n H\) attainable by changing \(x_0\) to \(x_0u\),
\(u\in\gamma_n\), by allowed automorphisms inducing the identity
on the abelianization. These automorphisms fix every lower central
factor, which proves closure. One can multiply a generator \(x_j\)
by \([x_k,x_l]\) modulo \(\gamma_3\), fixing all other generators,
by successive elementary operations, or by conjugation when \(j\)
is one of \(k,l\). Hence \(V_2=\gr_2 H\). For \(j\ne0\) the sum
of the individual replacements of \(x_j\) by \([x_k,x_l]\)
sends \(V_n\) into \(V_{n+1}\). Conjugating this latter
automorphism \(\beta\) by one realizing \(u\) gives the class of
\(u^{-1}\beta(u)\), by the commutator product identities.
In any comb of length \(3\) to \(10\) one of the six letters
other than \(x_0\) occurs at most once. If present, make it initial
by Jacobi. Replace the first bracket by that letter. The shorter
comb has just one occurrence of it, so a single replacement restores
the original bracket. Induction gives \(V_n=\gr_n H\) through
\(n=10\). Correcting one weight at a time proves the assertion.

Let \(\mathcal S\) consist of the conjugates of \(x_i,x_ix_j\)
for \(i\ne j\), and let \(\mathcal P=\{a+a^*:a\in A\}\).
The squares of \(\mathcal S\) generate \(H^2\), since killing them
gives commuting involutions. For \(y\in\mathcal S\), \(Y=y-1\)
satisfies the first two identities of \eqref{eq:criterion} by
transport. Hence \(y^2=1+t'\) with
\(t'=Y^2=y+y^{-1}\in\mathcal P\cap J^2\) and \(t'At'=0\).
If \(p'\in\mathcal P\) satisfies \(p'Ap'=0\), the increment of
\([1+p',h]\) is \(p'+h^{-1}p'h\), with the same two properties.
Each commutation raises degree by one. Starting at \(H^2\) and
commuting nine times gives a subgroup containing \(\gamma_{11}\)
generated by \(1+p'\) with \(p'\in\mathcal P\cap J^{11}\).
Products now add the increments.

Write \(F(g)=g^2+g+g^{-1}+1\). If \(F(g)=0\) and \(t'At'=0\),
expansion gives
\[
 F(g(1+t'))=E(g,t')=gt'g+g^{-1}t'+t'g^{-1}+t'.
\]
At \(g=x_0\) this is \(X^2t'+Xt'X+t'X^2\).
Since \(J^{22}=0\), \(F\) therefore vanishes on
\(x_0\gamma_{11}\), and hence on every odd word.
If \(h\) is a product of generating squares and \(F(h)=0\),
both \(hy,hy^3\) are odd. Thus \(E(hy,t')=0\) for \(t'=Y^2\).
Using \(yt'=t'y=t'\) gives
\[
 E(hy,t')y^{-1}=E(h,t')+Yh^{-1}t'+t'h^{-1}Y=E(h,t').
\]
The last equality uses the transported sandwich identity.
It follows that \(F(hy^2)=0\). This proves the result on \(H^2\)
by induction, and every even word lies there. Finally
\(gF(g)=(g-1)^3\).
\end{proof}

The numerical input to the algebra verification is a list of
\(295425\) words of degrees zero through twenty, including the
empty word, and fourteen sparse binary tables giving left and
right multiplication by the seven letters. They are generated
in increasing degree and support by reducing extensions of
basis words, using associativity overlaps, sampled cubic relations
and closure of the relations on full support. No completeness
of this set of relations is needed. The checks use only the
proposed words and tables.

Check that the list is closed under initial segments, that a
basis word evaluates from the empty word to its own coordinate,
and that left and right multiplication agree on \(1\) and raise
degree. Check that every left table commutes with every right
table on every basis vector. This makes the kernel of evaluation
from the free algebra a two-sided ideal, since left multiplication
can be moved past every right multiplication. The list therefore
gives a basis of an associative algebra with \(J^{21}=0\).
For each of a cycle, a transposition, inversion, the elementary
multiplication and the anti-involution, evaluate the substituted
basis words. Check on every basis vector that the map intertwines
right multiplication by each letter with multiplication by its
image, on the left in the reversing case. The generator images
give surjectivity and the reversing map squares to the identity.
Test the two linear identities of \eqref{eq:criterion} on every
basis vector and the cube at \(X\). All these comparisons give
zero differences.

Use \(A^7\rtimes H\) with right action and generators
\((e_i,x_i)\), where \(e_i\) is now an \(A\)-module basis vector.
The exponent divides four by Lemma~\ref{lem:cubic}. For an interval
\([a,b]\) of weights use translations modulo \(J^b\).
On \(\gamma_a\) this is additive when \(2a-1\ge b\), since
the translation is in \((J^{a-1})^7\) and the linear part is
in \(1+J^a\). It kills \(\gamma_{b+1}\).
Generate candidate commutator lists by bracketing with all seven
letters and retaining independent translations. Re-evaluate
each retained word from its letters. In this verification a prefix
of length \(b-j+1\) of a word of length \(j\) is evaluated as a
signed group word. In the remaining steps, if the current pair
is \((m,1+H')\), the next linear increment \(H''\) and translation
satisfy, to the required precision,
\[
 H''\equiv x_i^{-1}(H' X_i+X_i H'),\qquad
 m'\equiv m X_i+e_i(H'+H'').
\]
With pair multiplication \((m,g)(v,h)=(mh+v,gh)\),
the exact increment is
\((1+H')^{-1}x_i^{-1}(H'X_i+X_iH')\).
The translation formula omits \((m+e_iH')H''\). At prefix length \(l>b-j\)
the discarded degrees are at least \(2l+1\) for the linear
increment and \(2l\) for the translation. The retained relative
precision is \(b-j\le2\), so the omissions do not affect the
final reading. Check that each occupied coordinate has support
equal to that of the commutator, counting the module index.
Elimination within each support gives the following ranks.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Weights&2&3&4&5--7&8&9--10&11&12\\
Rank&21&112&518&13371&11891&36351&19293&16491\\
Full support&0&0&0&85&600&6461&6945&8224\\
\midrule
Weights&13&14&15&16&17&18&19\\
Rank&12082&7133&3591&1561&476&112&28\\
Full support&7539&5418&3101&1414&476&112&28\\
\bottomrule
\end{tabular*}
\end{center}
Including \(14\) for abelianization gives \(123045\).

\subsection{Full support in weight thirteen}

We replace the full-support lower bound in weight thirteen.
For \(k=0,1,2,3\) there are \(m=7-k\) ordinary letters, of which
\(d=6-2k\) are doubled. The following calculation uses three sets
of readings in succession.
\[
\begin{array}{c|r|r|r|r}
 k &\binom7k\binom md&\text{polarized rank per profile}
       &\text{polarized total}&\text{additional rank}\\ \hline
 0&7&84&588&1\\
 1&105&35&3675&0\\
 2&210&14&2940&126\\
 3&35&6&210&0
\end{array}
\]
For the first reading fix the initial ordinary letter. Enumerate
all actor permutations on the \(m\) letters for odd \(m\). For
even \(m\) add a pair of actors and sum over their common color.
For each comb evaluate all \(3^m\) assignments and retain the
three output coordinates. For odd \(m\) append one more actor as
an output decoration. On the resulting even set of inputs
prescribe colors \(1,2\) at each possible pair in increasing order,
pair the other inputs in all ways and sum over paired colors.
Read output color \(3\). Binary elimination of the comb readings
gives the third column. Lemma~\ref{lem:contract} transfers these
tests to the prescribed profiles.

For the second reading fix tripled letters \(5,6\). Use all ten
double subsets \(D\) of \(\{0,\ldots,4\}\). The initial letter
is the least ordinary letter outside \(D\). In the following
four lists a digit specifies the index of an actor slot.
\[
             425031,\qquad254031,\qquad405321,\qquad054321 .
\]
Slots \(0,1\) are \(5,\wh5\). Slots \(2,\ldots,5\) are the
remaining four ordinary letters in increasing order, squared
on \(D\). Replace slot \(2\), say \(Z\), by \(6,Z,\wh6\).
The four lists before this last insertion have end sum one at
\(0,1\) and zero contracted tests, checked by enumerating the
matchings of Lemma~\ref{lem:paths}. Thus the resulting candidates
are in the first kernel.

For each \(a<b\) of the five ordinary letters identify \(a\) with
\(b\), and separately send \(a\) to the square of \(b\).
Read the rank-six coordinates in weights thirteen and fourteen,
respectively. In the second case a doubled \(a\) gives zero at
the specified weight. The extra degree is justified by full
support and Lemma~\ref{lem:sub}. Compute the spans of commutators
by multiplicity recursively, bracketing each basis with each
generator. In each of these two target factors group the
full-support spans by triple set. Concatenating bases of these
spans gives independent rows of total ranks \(604,245\), respectively.
In weight thirteen the six supports of size five contribute a
further \(6\cdot15=90\) dimensions, giving \(694\) for the whole
factor. In weight fourteen the proper supports contribute zero.
The program checks both counts and decodes the folded words
using only the full-support rows. Project onto the
triple set consisting of \(5,6\) and the merged letter.
A different source triple set cannot supply both unmerged
triples. Stacking these coordinates for the two substitutions
and ten pairs gives a binary matrix on the ten candidates of
rank six. This contributes \(6\binom72=126\).

Finally take the \(1068\) terms above with letter \(1\) doubled.
Square the letters \(0,3,4,5,6\), keeping \(2\) single. This is a
weight-thirteen product with zero polarization by the split
calculation in weight eight. It gives zero under the preceding
triple-set projections. Give each letter two ordered marks.
The initial square gives a bracket, the two occurrences of \(1\)
give both orders, and \(2\) gives consecutive actions. The circuit
test of Proposition~\ref{prop:boundary} gives one. Directly, fix
one of the seven matching edges and run over the \(2^6\) orientations
of the others. Only one assignment has all within-block inner
products one, and the \(1068\) terms sum to one there.
The test kills the weight-fourteen symmetrizations as in that
proposition. This supplies one more independent direction.

\begin{proposition}\label{prop:seven}
The group \(B_7\) has class \(19\) and order \(2^{123046}\).
The factor orders and the contributions of full support are as follows.
\begin{center}\normalfont\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
\(n\)&1&2&3&4&5&6&7&8&9&10\\
\(\log_2|\gr_n|\)&14&21&112&518&1806&4004&7561&11891&16640&19711\\
\(f_{7,n}\)&0&0&0&0&0&0&85&600&2031&4430\\
\midrule
\(n\)&11&12&13&14&15&16&17&18&19\\
\(\log_2|\gr_n|\)&19293&16491&12083&7133&3591&1561&476&112&28\\
\(f_{7,n}\)&6945&8224&7540&5418&3101&1414&476&112&28\\
\bottomrule
\end{tabular*}
\end{center}
\end{proposition}

\begin{proof}
The full-support lower bound is \(7540\). Proper
supports already give \(315+4228=4543\), so the weight-thirteen
rank is at least \(12083\). The corrected bounds now coincide
on every interval. Equality of an interval sum with the sum of
the individual upper bounds forces equality in every weight.
Subtracting the proper supports in Lemma~\ref{lem:small} yields
the indicated full-support row. The last nonzero weight is nineteen.
\end{proof}

\section{Formal verification}\label{sec:formal}

\subsection{Statements and arrangement of the proof}

In Lean, \verb|Burnside.B r| is the group
\begin{small}
\begin{verbatim}
PresentedGroup (Set.range (fun w : FreeGroup (Fin r) => w ^ 4))
\end{verbatim}
\end{small}
In particular the relators range over all words. Finiteness and
nilpotence for every finite rank are proved in the rank-six
development. Write \(G=\verb|Burnside.B r|\). The index in
\verb|L G i| starts at zero, so this subgroup is \(\gamma_{i+1}(G)\).
The following are the conclusions of the three theorems in
\path{AllSeeds.lean}, in the namespace \verb|Br4|. Here \(r,i\)
are natural numbers.
\begin{description}
\item[\texttt{all\_order}.] \(\verb|Nat.card G|=2^{\texttt{exponent}\ r}\)
and the image of \(\verb|exponent r|\) in \(\mathbf R\) is
\verb|closed r|, the expression for \(N_r\) in
Theorem~\ref{thm:order}.
\item[\texttt{all\_factors}.] The relative index
\verb|(L G (i+1)).relIndex (L G i)| is
\(2^{\texttt{predicted}\ r\ (i+1)}\). In \path{Formulas.lean},
\verb|row s n| is \(f_{s,n}\) of Theorem~\ref{thm:layers} and
\verb|predicted r n| is its binomial sum over \(s\), with zero
contribution from the empty support.
\item[\texttt{all\_nilpotency}.] If \(7\le r\), then
\(\verb|Group.nilpotencyClass G|=3r-2\).
\end{description}
In ranks \(7,8,9\), \verb|orders_789| gives \(N_r=123046\),
\(837223\), \(5709579\), respectively, and \verb|classes_789|
gives the classes \(19,22,25\). The lists of factor orders are given by
\verb|factors_7|, \verb|factors_8| and \verb|factors_9| in
\path{AllSeedsNumbers.lean}.

The table gives some points of entry, omitting the extension
\texttt{.lean}. The last line concerns the value obtained in
Section~\ref{sec:seven}. Its separate upper and lower computations
are not used in the formal proof.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Section & Subject & Modules\\
\midrule
\ref{sec:filtration} & Deletions and substitution &
  \texttt{Support}, \texttt{JointLayers}, \texttt{Substitution}\\
\ref{sec:multi} & Multilinear spaces and tests &
  \texttt{CubicSpace}, \texttt{ListDimension}, \texttt{AllDiagonal}\\
\ref{sec:engel} & The Engel ideal &
  \texttt{Proposition12}, \texttt{WitnessBounds}, \texttt{Theorem14}\\
\ref{sec:fold} & Polarization and identification &
  \texttt{ProfileSum}, \texttt{VisibleRanks}, \texttt{ExactProfiles}\\
\ref{sec:mark} & Separating tests &
  \texttt{CircuitTest}, \texttt{AllSignals}, \texttt{AllLower}\\
\ref{sec:faces} & Relations among doubled sets &
  \texttt{FaceReduction}, \texttt{SeedThree}, \texttt{SeedCompare}\\
\ref{sec:count} & Support and total orders &
  \texttt{Small}, \texttt{PointOrder}, \texttt{Closed}, \texttt{AllSeeds}\\
\ref{sec:seven} & Rank seven &
  \texttt{AllRanksEight}, \texttt{AllSeedsNumbers}\\
\bottomrule
\end{tabular}
\end{center}
For the lower bound the tests with one additional mark are applied
directly at the required weights. For the upper bound,
\texttt{FaceReduction} reduces the relations to one for each odd
\(q\ge9\), the case \(q=7\) being treated in \texttt{FaceSeven}.
For \(q\equiv3\pmod4\) the relation is \(O_\varnothing=0\), as in
Proposition~\ref{prop:one}. For \(q\equiv1\pmod4\) it suffices to
prove \(O_{\{i\}}=0\) for one \(i\). We describe how this is done.

\subsection{A cyclic identity}

The proof of Proposition~\ref{prop:star} above first makes two
normal closures abelian and then lifts a relation through two
successive factors. In Lean the correction terms are obtained
from an identity in the group itself. Put
\[
 V(l,b,i,d)=[l,i^2,d,b,d,d]\,[l,d,b,i^2,d,d].
\]
In every group of exponent dividing four,
\[
 V(b,c,a,d)\,V(c,a,b,d)\,V(a,b,c,d)
       =\prod_{w\in\mathcal W}[a,w].
\]
Here \(\mathcal W\) is the ordered list of \(74\) words
\verb|tails| in \path{SeedCyclicData.lean}, with \(0,1,2,3\)
standing for \(a,b,c,d\), and \([a,w]\) appends the letters of
\(w\) in order. Each commutator on the right uses all four
letters, with at least five occurrences of \(a,b,c\) altogether,
including the initial \(a\). To verify the identity one evaluates
the two words on the first four generators in the affine
representation of \(B_6\) of \cite{SH}. Faithfulness
(\verb|Burnside.Model.faithful_affine|) gives equality in \(B_6\).
An arbitrary substitution gives the assertion, with no restriction
on \(d\). The check and the deduction are in \texttt{SeedCyclicRun},
\texttt{SeedCyclicProof} and \texttt{SeedCyclic}.

Fix a letter \(o\) and take three distinct letters \(a,b,c\)
different from \(o\). Put \(C=\{a,b,c\}\) and take for \(d\)
the product of the other \(q-3\) letters in a fixed order.
In weight \(q+2\) on full support, modulo \(R\), let \(W_C\)
be the sum of the profile spaces in which each letter outside
\(C\) occurs just once. Apply successive deletion differences
to extract full support. In the correction terms the five
occurrences in \(C\) are retained, and each of the \(q-3\)
other letters is now required. Thus the corrections start in
weight \(q+2\), and in that weight belong to \(W_C\)
(\texttt{SeedTree}, \texttt{SeedWall}).

The calculation in \texttt{SeedCompare} gives for the first
factor on the left, after extraction, an element of
\(\gamma_{q+2}\) whose image modulo \(R\) and \(W_C\) is
\(O_{\{a\}}\). We indicate the two checks in this calculation.
For \(V(l,b,i,d)\) the two terms in operator notation are
\(NAbAA+AbNAA\), where \(N\) denotes the slot for \(i^2\),
\(b\) denotes the action of the other actor minus one, and \(A\)
is the ordered product of the ordinary units minus one.
Applying the cyclic identity
in the marked group with the initial letter a translation,
the other actor a single mark and the square taken on a product
of two marks \(x,y\) gives the relation with \(N\) replaced by
\(xy+yx\) in the list algebra. The other two
cyclic factors and the corrections disappear. The splitting
test then puts the multilinear part in the path kernel
(\texttt{SeedMarked}, \texttt{SeedInvisible}).
Its remaining comparison coefficient is computed by a recurrence
on seven binary entries. For every initial state the values after
six and two steps agree, by finite reduction in the kernel of
Lean. The recurrence therefore has period four from the second
step on. Since \(q-3\equiv2\pmod4\), the value from the empty
state is zero (\texttt{SeedMachine}, \texttt{SeedScalar}).
This permits cancellation of the lowest terms. The end
coefficient for each ordinary doubled letter is one
(\texttt{SeedResponse}, \texttt{SeedBalance}). After the square
substitution these give precisely the terms \(h_{\{a,j\}}\)
with \(j\notin C\); the other corrections lie in \(W_C\).

Consequently \(O_{\{a\}}+O_{\{b\}}+O_{\{c\}}\in W_C\).
For a four-set \(D\) containing \(a\) and missing \(o\), add
the three such relations on triples in \(D\) containing \(a\).
This gives \(O_{\{a\}}\in W_D\), with \(W_D\) defined in the
same way. Choose two such four-sets meeting only in \(a\).
The path tests vanish on \(O_{\{a\}}\). Within either four-set
the remaining terms can therefore be written as a sum of
\(h_{\{i,j\}}\) with both indices in that set: a triple leaves
an even number of ordinary letters and has zero kernel.
The pairs avoiding \(o\) are independent by the separating
tests of Section~\ref{sec:mark}. No pair lies in both four-sets,
so \(O_{\{a\}}=0\) (\texttt{SeedIntersect}, \texttt{SeedTriangle}).
This is the starting relation used in Corollary~\ref{cor:allfaces}.

\subsection{Verification of the computations}

For each of the three general theorems the list given by
\verb|#print axioms| is
\begin{small}
\begin{verbatim}
[propext, Classical.choice, Lean.ofReduceBool, Lean.trustCompiler, Quot.sound]
\end{verbatim}
\end{small}
The two entries with prefix \texttt{Lean} arise from evaluating
closed Boolean expressions by compiled code. Their use requires
trust in the compiler and the execution of that code. The
implications from the tests to the group assertions are proved in
Lean. The programs producing the tables and the proposed relations
are not assumptions of the proofs. Replaying the modules with
\texttt{leanchecker} uses the same implementation of Lean and
retains the same trust assumptions.

The general development has \(540\) modules including the audit.
In a single-threaded run with the earlier modules already built,
the final \(40\) proof modules took \(460\) seconds to compile
and \(632\) seconds to replay. Peak resident memory for one
process was \(5.7\) GiB. The separate audit took \(235\) seconds.
These figures exclude the rank-six build and mathlib.

\appendix
\section{Reproduction of the finite calculations}\label{sec:replay}

Paths below are relative to the directory \path{anc/} of the
accompanying files. The short verification
requires Python 3.10 or later with NumPy and a C++17 compiler. Run with
assertions enabled. The following invocation writes a fresh
transcript and leaves the reference files unchanged.
\begin{small}
\begin{verbatim}
mkdir -p runs/br4_paper
PYTHON=python3 bash code/br4_exact/paper_replay.sh \
  > runs/br4_paper/check.log
\end{verbatim}
\end{small}
A successful run ends with \texttt{All replay checks passed.}
The group collection and Lie calculations in
Lemma~\ref{lem:short} use \path{code/br4/groups.py},
\path{code/br4_exact/local.py} and \path{code/br4_exact/boundary.py}.
The last also evaluates the matrix of Proposition~\ref{prop:top}
and, with \texttt{--six}, performs Lemma~\ref{lem:small}.
The inputs to the finite checks for Lemmas~\ref{lem:scalar},
\ref{lem:mixed} and \ref{lem:partial} are generated from the
displayed formulas by \path{code/br4_exact/scalar_all.py} and
\path{code/br4_exact/star.py}. The integer check
\path{code/br4_exact/final.py --offline} compares the sums through
rank \(32\), using the recursion \(a_0=0,\ a_1=1,\
a_{r+2}=8(a_{r+1}-a_r)\) for the radical term of
Theorem~\ref{thm:order}. The rank-six lower bound is cited
from \cite{SH}. It can also be regenerated by compiling and running
\path{burnside-6-4/verification/lower.cpp} with C++17.

For Proposition~\ref{prop:seven} the short verification uses the
two recorded large computations. It recomputes both corrections.
Each row in \path{data/br4_exact/odd6.txt} has the form
\verb!left|segment|right!, allowing empty contexts.
The digits are actor labels. The norm and mark checks use
\path{code/br4_final_audit/weight8.py}. The three weight-thirteen
calculations use \path{code/b74/polar13.cpp},
\path{code/b74/fold13.py} and \path{code/b74/weight13.py}.
Fresh outputs are compared with the corresponding transcripts
under \path{runs/b74/}. The join in \path{code/b74/report.py}
uses exact integer ranks. The reference comparison with the
factor formula is performed after the two corrected totals have
been computed.

To regenerate the large rank-seven computations, use a work
directory on a machine with sufficient memory. In the following
commands \verb|$work| denotes such a directory. Peak memory in
the recorded runs was approximately \(22\) and \(32\) GiB,
respectively. The programs generate their candidate data internally.
\begin{small}
\begin{verbatim}
python3 -B -S code/b74/upper.py 7 > "$work/upper.log"
g++ -O3 -std=c++17 code/b74/lower.cpp -o "$work/lower"
"$work/lower" > "$work/lower.log"
python3 -B -S code/b74/report.py --upper-r7 "$work/upper.log" \
  --lower-r7 "$work/lower.log" --out "$work"
\end{verbatim}
\end{small}
The upper transcript must end the factor sequence with zero.
The lower transcript must include the algebra checks and every
interval through weight nineteen. The respective uncorrected
totals are \(123047\) and \(123045\). The reported final pair is
\(123046,123046\).

\section{Building and replaying the Lean proofs}\label{sec:lean-replay}

Use Lean~4.28.0 with Lake, Python~3.10 or later, \texttt{g++}
with C++17, Bash and GNU Make. The rank-six package pins the
mathlib version. Starting in the directory containing
\path{main.tex}, run
\begin{small}
\begin{verbatim}
cd anc/burnside-6-4/lean
python3 prepare.py --compare
lake exe cache get
cd ../..
bash lean/check.sh build
bash lean/check.sh audit
bash lean/check.sh replay
\end{verbatim}
\end{small}
The first command after changing directory regenerates the four
rank-six inputs and compares the three supplied files byte for
byte. It writes the missing action table to \path{Data/actions.txt}.
With a populated cache the \texttt{lake} command may be omitted;
set \verb|BR4_PACKAGES| to the corresponding \path{.lake/packages}
directory if it is elsewhere.

The build compiles the rank-six and general modules in that order.
Each \path{Audit.lean} writes its report to \path{.build/axioms.txt}
in the corresponding source directory. The audit command checks
the lists of axioms and uses \path{lean/statements.sh} to check
the conclusions with the fourth-power presentation and the lower
central series written out. The last command runs a separate
\texttt{leanchecker} process for each proof module. The proof
guide in \path{anc/lean/README.md} gives the locations of the
certificates and the reference records.

\section*{Acknowledgments}
We thank Claude (Anthropic) and GPT (OpenAI) for their assistance with this work.

\end{document}